\documentclass[11pt,oneside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,left=1.12in,right=1.12in,top=1in,bottom=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Growth and frequencies of the five symbols in OEIS A306211},
  pdfauthor={Nathan M. Nichols}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\word}[1]{\text{\texttt{#1}}}
\newcommand{\fib}{\operatorname{Fib}}
\newcommand{\seq}[1]{\href{https://oeis.org/A#1}{\textup{A#1}}}
\newcommand{\ind}[1]{\mathopen{[}#1\mathclose{]}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\nd}{\psi}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathop{}\!d}

\newcommand{\btag}[1]{\mathtt{#1}}
\newcommand{\lf}[1]{\lfloor #1\rfloor}
\newcommand{\abs}[1]{\lvert#1\rvert}

\title[The five symbols in OEIS A306211]{Growth and frequencies of the five symbols\\ in OEIS A306211}
\author{Nathan M. Nichols}
\thanks{Manuscript and original figures under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Accompanying software under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}
\date{}
\keywords{Run lengths, combinatorics on words, Fibonacci substitution, local limit theorem, Lean}
\begin{document}
\raggedbottom
\begin{abstract}
Start with \(1\). At each step append the lengths of all maximal
constant runs of the current word, in order. We prove that precisely
\(1,2,3,4,5\) occur in the resulting sequence, settling a conjecture
of Peter Kagey. Each occurs infinitely often, but only \(1\) and \(3\)
have positive limiting frequency.

By iterating the run transform on each generation we obtain exact
formulas for its length and all five letter counts. Generation \(n\)
has length of order \(\phi^n n^{-\log_2\phi}\), where \(\phi\) is the
golden ratio. After division by this scale the lengths have an interval
of limit points whose endpoints differ by a factor of \(\phi\). The same
array of binomial sums explains the drops in normalized length and
the Gaussian peaks in the rescaled number of fives. We determine the
growth rates between peaks and the distribution of positions of fives.

For a block of length \(s\) chosen uniformly from the first \(N\)
letters, we compare its distribution with that of the Fibonacci word
coded by \(0\mapsto13,\ 1\mapsto11\). For nondecreasing \(s=s(N)\),
the total variation distance tends to zero exactly when
\(\log s=o(\sqrt{\log N})\). Near a peak we give the transition
profile both for this distance and for the probability that the
block contains a five. We formalize the results in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}
For a finite word \(w\) of positive integers, write \(R(w)\) for the
list of lengths of its maximal constant runs, in order. For example,
\(R(\word{111522})=\word{312}\). Each length is a single letter.
Juxtaposition denotes concatenation. Put
\[
 W_1=\word{1},\qquad W_{n+1}=W_n R(W_n).
\]
The first six generations are
\[
 \word{1},\quad\word{11},\quad\word{112},\quad\word{11221},
 \quad\word{11221221},\quad\word{1122122122121}.
\]
Their limit \(W\) is A.~D. Skovgaard's \seq{306211} in the OEIS
\cite{oeis}. In 2019, Kagey conjectured that every term was at most
five, while Sloane conjectured that every positive integer would occur
\cite{oeis,sloane}. Chaffin reported a maximum of five through
generation 65 and observed that the numbers of generations between
successive final fours began \(4,8,16,32\) \cite{oeis,chaffin}.

\begin{theorem}\label{thm:alphabet}
The letters in \(W\) are exactly \(1,2,3,4,5\). Each occurs infinitely
often. Their respective first positions, starting at one, are
\(1,3,37,60,255\). For \(n\ge4\) the boundary between \(W_n\) and
\(R(W_n)\) always separates two different letters.
\end{theorem}

This completes the first-occurrence sequence \seq{323829}, whose
terms from the sixth onward are all \(-1\). The first \(5\) is easy
to locate. Run 93 in \(W_{11}\) comprises five
ones at positions 151 through 155. As \(|W_{11}|=162\), its length
appears at position \(162+93=255\). Ruling out a six requires more
information. A bound on the runs of the current word alone will not
propagate through successive run transforms. For instance, every
run of \(\word{121212}\) has length one, but applying \(R\) twice
gives \(R(\word{111111})=\word6\).

\subsection*{The stack of run transforms}
Fix a generation \(n\). Write \(W_n\) at the top of a column and
apply \(R\) to each word to get the word immediately below it.
We call the resulting list of words a \emph{stack}. Here are its
first four rows, with an example on the right.
\[
\begin{array}{l@{\qquad\qquad}l}
 \text{Generation }n&\text{Generation }5\\[2pt]
 X_0=W_n&X_0=\word{11221221}\\
 X_1=R(W_n)&X_1=\word{22121}\\
 X_2=R^2(W_n)&X_2=\word{2111}\\
 X_3=R^3(W_n)&X_3=\word{13}\\
 \multicolumn{1}{c}{\vdots}&\multicolumn{1}{c}{\vdots}
\end{array}
\]
Moving down one row applies \(R\). Moving to the next generation
concatenates the top two rows to give \(W_{n+1}=X_0X_1\), then
builds a new stack from that word.

The proof keeps only a finite number of rows at each generation
(Section~\ref{sec:stack}). From generation 12 on, exactly one of
these rows ends in a four. Following that row until it reaches the
top tells us when \(W_n\) itself ends in a four.

\begin{theorem}\label{thm:end}
Let \(e_n\) denote the last letter of \(W_n\) and put
\(t_k=2^k+k+5\) for \(k\ge2\). Then \(e_n=4\) precisely at the \(t_k\).
More explicitly the first ten values form \(\word{1121111311}\) and
\[
 e_{t_k}\cdots e_{t_{k+1}-1}
     =\word{4}\,(\word{13})^{2^{k-1}-1}\,\word{11}.
\]
\end{theorem}

For example, \(e_{16}\cdots e_{24}=\word{4}(\word{13})^3\word{11}
=\word{413131311}\). Each digit here is the last letter of a
different generation.

Write \(L_n=|W_n|\). Let \(C_i(n)\) count occurrences of \(i\) in
\(W_n\) and \(C_i^*(N)\) count them in the first \(N\) letters of \(W\).
Thus \(C_i^*(L_n)=C_i(n)\). Related OEIS entries record the lengths
\seq{306215}, last letters \seq{306333}, counts \seq{323479}, and positions
of threes, fours and fives (\seq{323476}, \seq{306222}, \seq{306223}).
Unless a base is displayed, logarithms are natural.

\subsection*{Why were there so many fives in generation 65?}
Chaffin found that about \(6.1\%\) of the letters in \(W_{65}\)
were fives \cite{oeis}. Our exact counts give
\(C_5(65)=619\,483\,393\,941\) and \(L_{65}=10\,228\,800\,161\,220\).
The proportion \(C_5(n)/L_n\) tends to zero, even though
\(C_5(n)\) grows exponentially. As Figure~\ref{fig:frequency} shows,
the fives nearly disappear between peaks.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{frequency.pdf}
\caption{The percentage of fives in \(W_n\) for \(90\le n\le4200\).
It falls from \(4.49\%\) at \(n=125\) to less than \(0.000004\%\)
at \(n=350\), then rises to \(2.36\%\) at \(n=476\).
Each tick doubles the generation number.}
\label{fig:frequency}
\end{figure}

\subsection*{Counting fives in the stack}
Let \(C_i(n,j)\) count \(i\) in row \(X_j\) at generation \(n\),
so \(C_i(n,0)=C_i(n)\). For fives, \(W_{n+1}=X_0X_1\) gives
\[
 C_5(n+1)=C_5(n,0)+C_5(n,1).
\]
Does adding neighboring counts work farther down the stack?
At generation 14, \(X_4\) contains six fives and \(X_5\) contains
two. Yet at generation 15, row four contains \emph{nine} fives.
Where did the extra five come from?

In this step the new row three is \(X_3X_4\). The last run of
\(X_3\) is \(\word{111}\) and the first run of \(X_4\) is \(\word{11}\).
Transforming the two words separately gives \(\word{3}\) and
\(\word{2}\) at the join. Transforming them together gives a
single \(\word{5}\).

From generation 12 on, we account for such joins by adding a
\emph{correction bit} \(\beta(n,j)\) to each count at a retained
level \(j\ge4\). Choose the odd levels if \(W_n\) ends in
\(\word{11}\) and the even levels otherwise. The bit is one if
the level is chosen and \(X_j\) ends in a three, and zero otherwise.
The bit changes only the count used in the calculation.

For example, \(W_{14}\) ends in \(\word{51}\), so we choose even
levels. Row four ends in \(\word{13}\), so its adjusted count is
\(6+1=7\). Row five has odd index, so its count stays at two.

Arrange the adjusted counts \(H(n,j)=C_5(n,j)+\beta(n,j)\) in a
table with a row for each generation and a column for each level.
With one exception described below, each entry is the sum of the
entry directly above it and the entry diagonally above to its right.
This is Pascal's rule with the columns aligned,
\[
 H(n+1,j)=H(n,j)+H(n,j+1).
\]
Here are three columns of the table and the sums we can read off.
\[
\begin{array}{c@{\quad}rrr}
\toprule
 n & j=4 & j=5 & j=6\\ \midrule
 14 & 7 & 2 & 1\\
 15 & 9 & 3 & 2\\
 16 &12 & 5 & 4\\ \bottomrule
\end{array}
\qquad
\begin{aligned}
 H(15,4)&=7+2=9,\\
 H(15,5)&=2+1=3,\\
 H(16,4)&=9+3=12.
\end{aligned}
\]
Since \(W_{15}\) ends in \(\word{11}\), the bit at level four is
now zero. Thus the nine in the table counts the nine actual fives,
including the one created at the join.

The exceptional steps are those that reach generation \(t_k-2\)
for \(k\ge3\). At each such step add one more to each sum in
columns \(4\) through \(2^k+1\). Section~\ref{sec:bit} shows how
this produces the row for generation 14 and explains how to fill
the columns beyond the last retained level.
Pascal's rule spreads each extra unit according to the binomial
coefficients. Their sums give the main term of \(C_5(n)\).
Weighting these sums by Fibonacci numbers gives the main term of \(L_n\).

\subsection*{Where are the peaks?}
After rescaling, \(C_5(n)\) follows a binomial mass function and
\(L_n\) follows its cumulative distribution. All six constants below
come from the golden ratio.
\begin{center}
\small
\begin{tabular}{@{}clrl@{}}
\toprule
Symbol & Exact value & Approximation & Role\\
\midrule
\(\phi\) & \((1+\sqrt5)/2\) & \(1.618034\) & Golden ratio, growth factor for length\\
\(r\) & \(\phi^{-1}\) & \(0.618034\) & Limiting ratio \(L_{n-1}/L_n\)\\
\(q\) & \(r^2=1-r\) & \(0.381966\) & Binomial success probability\\
\(\alpha\) & \(\log_2\phi\) & \(0.694242\) & Exponent in the length scale \(\phi^n/n^\alpha\)\\
\(c\) & \(1+\phi^2\) & \(3.618034\) & Coefficient of \(2^k\) in the peak center\\
\(\sigma\) & \(\phi^{3/2}\) & \(2.058171\) & Coefficient of \(2^{k/2}\) in the peak width\\
\bottomrule
\end{tabular}
\end{center}
At scale \(2^k\) with \(k\ge3\), the Gaussian approximation to the
rescaled count of fives has center \(n_k\) and standard deviation
\(\sigma_k\) given in generations by
\begin{equation}\label{eq:parameters}
 n_k=c\,2^k+k+3,\qquad \sigma_k=\sigma\,2^{k/2}.
\end{equation}
Chaffin stopped at generation 65, close to \(n_4\simeq64.89\).
The next center is \(n_5\simeq123.78\), and the percentage of fives
peaks at generation 125 (Figure~\ref{fig:frequency}).

Figure~\ref{fig:growth} shows why the growth order alone misses
these peaks. The normalized lengths \(n^\alpha L_n/\phi^n\)
oscillate between limiting extremes
\(3.533847\ldots\) and \(5.717884\ldots\).
Near each drop the fives are distributed uniformly on the scale
of the whole word. At other phases their limiting distribution can
be singular. For example, the initial fraction \(r\) of the word
asymptotically contains two thirds of its fives at \(n=4\cdot2^k\)
and half at \(n=6\cdot2^k\). Even at the peaks, their frequency is
only of order \(1/\sqrt n\).

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{growth.pdf}
\caption{Each drop in normalized length in (a) occurs near a peak in
the scaled frequency of fives in (b).
Panels (a) and (b) use integer counts for \(200\le n\le16384\).
Dashed horizontal lines show the limiting extrema.
Panel (c) compares two doubling cycles with the limiting exponent.
Panel (d) shows three limiting distributions of positions of fives.}
\label{fig:growth}
\end{figure}

\subsection*{What does a typical block look like?}
Choose a starting position uniformly among the \(N-s+1\) positions
where a block of \(s\) letters fits in the first \(N\) letters of \(W\).
At a peak, the fives are spread uniformly on the scale of the whole
generation. Yet a short block almost always misses them. In fact, for
each fixed \(s\) the entire distribution of the block approaches that
of a Fibonacci word coded by \(0\mapsto13,\ 1\mapsto11\).

How far can \(s\) grow with \(N\) before the difference becomes visible?
Near a peak, a block has an appreciable chance of containing a five
once \(\log s\) is of order \(\sqrt{\log N}\). In this range the
probability of seeing a five and the largest discrepancy over all
events on blocks have the same asymptotic profile.

Sections~\ref{sec:stack}--\ref{sec:limits} derive the counts and their
growth. Section~\ref{sec:positions} locates the fives and gives the
limiting frequencies of all five letters.
Sections~\ref{sec:windows} and~\ref{sec:cross} study blocks of fixed and
growing length. Section~\ref{sec:evenprefix} returns to the rarer even
letters and locates the \(j\)-th four.

\section{A closed family of stacks}\label{sec:stack}
To bound the letters of \(W_{n+1}\), we must control the run lengths
of \(W_n\). To repeat the argument we also need the run lengths of
the appended block \(R(W_n)\). We therefore keep several successive
transforms of \(W_n\) as rows of a stack. The first row is the word
we want. In the last row the word is short enough to write out in full.
This lets us end the induction step without assuming anything about
an infinite list of transforms.

\subsection{The invariant}
At generation \(n\ge12\) we retain \(d+1\) rows,
\(X_j=R^j(W_n)\) for \(0\le j\le d\). We call \(d\) the depth.
The row \(X_0\) is \(W_n\) itself. Call every letter other than
one a \emph{mark}.
All rows have length at least ten and use only letters from one to five.
In rows \(j\ge2\) no two marks are adjacent. From \(j=4\) on, a four
may occur only at the end and the only two allowed is the initial
letter of row five.

The tag of a row specifies its last letter and the length of the
last run. Write \(\btag a,\btag b,\btag c,\btag d,\btag e\) respectively
for \((1,3),(3,1),(1,1),(1,4),(4,1)\). The following are the required
prefixes and suffixes, with \(v\) any mark.
\[
\begin{array}{cc}
\toprule
 j&\text{prefix}\\\midrule
 0,1,2&\word{112},\,\word{221},\,\word{21}\\
 3,4,5&\word{14},\,\word{113},\,\word{215}\\
 \text{even }j\ge6 &\word{1113}\\
 \text{odd }j\ge7 &\word{313}\text{ or }\word{315}\\
\bottomrule
\end{array}
\qquad
\begin{array}{cc}
\toprule
 \text{tag}&\text{suffix}\\\midrule
 \btag a& v\word{111}\\
 \btag b&\word{13}\\
 \btag c& v\word1\\
 \btag d,\btag e& v\word{1111},\,\word{14}\\
\bottomrule
\end{array}
\]
A state records the tags of the first \(d\) rows and the entire
last row \(X_d\). Its tag can be read from the word itself.
The states in the table have at most two nonnegative integer
parameters \(u,s\). We call its type \(A,B,C,D\) or \(E\).
The tags of the five final rows are, in order,
\(\btag b,\btag a,\btag b,\btag c,\btag d\).
\begin{equation}\label{eq:states}
\begin{array}{lll}
\toprule
\text{state}& \text{tags of }X_0,\ldots,X_{d-1} & X_d\\\midrule
 A(u,s)&(\btag{ab})^{u+1}\btag{cde}(\btag{ab})^s\btag a &\word{1113111313}\\
 B(u,s)&\btag b(\btag{ab})^u\btag{cde}(\btag{ab})^{s+1} &\word{11131113131113111}\\
 C(s)&\btag{cde}(\btag{ab})^{s+1}\btag a&\word{11131113131113111113111313}\\
 D(s)&\btag{de}(\btag{ab})^{s+3}&\word{1113111115151}\\
 E(s)&\btag e(\btag{ab})^{s+3}\btag c&\word{11131111151511151111}\\
\bottomrule
\end{array}
\end{equation}
All depths are even and at least six. Direct computation at \(n=12\)
gives \(A(0,0)\), with row lengths \(260,156,91,52,27,16,10\).
The row prefixes, suffixes, alphabet restrictions and isolation of marks
are checked at the same time.

\subsection{Moving the boundary}
Write \(Y_j=R^j(W_{n+1})\). At level \(j\), a join \((i,k,w)\)
constructs \(Y_j\) from \(X_j,X_{j+1}\) by deleting \(i\) letters from
the end of the former and \(k\) from the beginning of the latter,
then inserting \(w\) between the two pieces. We use
\[
\begin{array}{cccccc}
 P&U(w)&X(w)&Z(w)&T(w)&V(w)\\
 (0,0,\eps)&(0,1,w)&(1,1,w)&(1,0,w)&(1,2,w)&(0,2,w).
\end{array}
\]
Here \(\eps\) is empty, as is any omitted argument.
The operation \(X(w)\) has an argument in parentheses to distinguish
it from a row \(X_j\).

At level zero we concatenate \(X_0\) and \(X_1\), so the join is
\(P\) by definition. Applying \(R\) to the result gives \(Y_1\).
If the two runs at the boundary merge, their combined length
replaces two entries in \(X_1X_2\). Otherwise the join stays plain.
We repeat this calculation at successive levels, keeping track of
the few entries changed at the preceding boundary.

The join is \(P\) at levels 0, 1 and 2. Indeed the first two
boundaries have a two on the right and a different letter on the left.
At level 2 the tags \(\btag{a},\btag{c},\btag{d}\) give the next joins
\(X(4),X(2),X(5)\), respectively, and either remaining tag gives \(P\).
For the rest of the stack use Table~\ref{tab:joins}.
\begin{table}[ht]
\caption{Moving a join from level \(j\) to level \(j+1\).
Multiple choices in a line are paired in order.}\label{tab:joins}
\centering
\begin{tabular}{@{}clll@{}}
\toprule
\(j\)&Join at \(j\)&Tag at \(j\)&Join at \(j+1\)\\\midrule
\(3\)&\(P\)&\(\btag a,\btag c\)&\(X(5),X(3)\)\\
 &\(X(2)\)&\(\btag d\)&\(X(311)\)\\
 &\(X(4),X(5)\)&\(\btag b,\btag e\)&\(U(1)\)\\\midrule
even \(\ge4\)&\(P\)&\(\btag a\)&\(P\)\\
 &\(U(1)\)&\(\btag a,\btag c\)&\(T(5),T(3)\)\\
 &\(X(5)\)&\(\btag b\)&\(U\)\\
 &\(Z,X(3)\)&\(\btag d\)&\(Z(3)\)\\
 &\(X(311),U(11)\)&\(\btag e,\btag b\)&\(V(3)\)\\\midrule
odd \(\ge5\)&\(P\)&\(\btag b\)&\(P\)\\
 &\(T(5)\)&\(\btag b\)&\(U(1)\)\\
 &\(U\)&\(\btag a,\btag c\)&\(X(5),Z\)\\
 &\(T(3)\)&\(\btag d\)&\(X(311)\)\\
 &\(Z(3)\)&\(\btag e\)&\(P\)\\
 &\(V(3)\)&\(\btag a\)&\(U(11)\)\\
\bottomrule
\end{tabular}
\end{table}

Here is a finite test for the table. Write the specified suffix on
the left as \(\ell S\), where \(S\) is the final run, and the specified
prefix on the right as \(Tz\), where \(z\) is one letter. Apply the
current join just to \(S,T\), obtaining \(w'\). Its ends differ from
the adjacent letters \(\ell,z\). Taking \(R(w')\) gives exactly the
result of the next join on \(R(S),R(T)\), since the two exterior runs
are undisturbed. For example, at an even level with join \(U(1)\) and
tag \(\btag a\), we have \(S=\word{111}\) and \(T=\word{21}\) or
\(\word{31}\). The join \(U(1)\) deletes the first letter of \(T\) and inserts a
one, giving \(\word{11111}\). Its transform is \(\word5\).
On the next level the old pieces are \(R(S)=\word3\) and
\(R(T)=\word{11}\). Replacing these by \(\word5\) deletes one
entry on the left and two on the right, exactly the join \(T(5)\).

This test also checks the invariant. For \(j<d\) the original prefix
on the left and suffix on the right survive since at most two letters
are removed from either row. No join deletes a five, and the inserted
words use only the permitted alphabet. From level four on the join
removes any final four on the left, and at level four it removes the
initial two on the right. To check isolation for levels \(j\ge2\),
inspect adjacent letters of \(\ell w'z\) for each choice of
\(\ell,S,T,z\) in the prefix and suffix lists. If both input pieces
have isolated marks, so does the output. Equivalently, assign an
adjacent pair of marks weight two when equal and one otherwise, all
other pairs weight zero. The weight sum for \(\ell w'z\) never
exceeds the sum for \(\ell S\) and \(Tz\) in these cases.

\subsection{Closure}
Let \(p\) be the zero-based index of the unique \(\btag e\)
in \eqref{eq:states}. In the five states it is respectively
\(2u+4,2u+3,2,1,0\). The following scan of Table~\ref{tab:joins}
shows why no new cases are needed.
\begin{itemize}
\item In \(A\) with \(p>4\), levels \(4\) through \(p-2\)
alternate \(U(1),T(5)\). The next two joins are \(T(3),X(311)\).
When \(p=4\), start with \(X(311)\) there. After \(p\), alternate
\(V(3),U(11)\).
\item In \(B\) with \(p=5\), the joins at \(4,5\) are \(X(3),Z(3)\).
For \(p\ge7\), levels \(4\) through \(p-2\) alternate \(X(5),U\),
then \(p-1,p\) use \(Z,Z(3)\). All later joins are plain in both cases.
\item In \(B\) with \(p=3\) and in \(D\), start at level four
and alternate \(U(1),T(5)\). In \(C,E\) alternate \(X(5),U\)
from level four, with \(Z\) replacing the final join in \(E\).
\end{itemize}
Each alternating part follows by iterating two lines of the table.
At \(d\) apply the join to the explicit \(X_d,R(X_d)\). The resulting
word is the new final row, or two more transforms give the final row.
This gives the complete transition table
\begin{equation}\label{eq:transitions}
\begin{array}{lclcc}
\toprule
\text{old state}&\text{join at }d&\text{new state}&d_{\rm new}-d&
\text{extra tags}\\\midrule
 A(u,s)&U(11)&B(u,s)&0&-\\
 B(u+1,s)&P&A(u,s+2)&2&\btag{ba}\\
 B(0,s)&U(1)&C(s)&0&-\\
 C(s)&X(5)&D(s)&2&\btag{ab}\\
 D(s)&U(1)&E(s)&0&-\\
 E(s)&Z&A(s+2,0)&2&\btag{ea}\\
\bottomrule
\end{array}
\end{equation}
The first \(d\) new tags are the old tags at \(1,\ldots,d\),
including the tag of the old final word. For instance, in state \(A\)
the final word has transform \(\word{313111}\). At depth \(d\)
the join \(U(11)\) deletes the initial three of this transform and
inserts \(\word{11}\). Thus the block appended to the final word
is \(\word{11}\,\word{13111}=\word{1113111}\), giving the type \(B\)
word. The six
substitutions in \eqref{eq:transitions} also check all new row
conditions at and beyond \(d\). This completes the induction.

\begin{proof}[Proof of Theorem~\ref{thm:alphabet}]
The invariant gives the bound, and nesting covers earlier generations.
The join at zero is between different letters, as is checked directly
for \(4\le n<12\). Hence
\begin{equation}\label{eq:block}
 R(W_{n+1})=R(W_n)R^2(W_n)\qquad(n\ge4).
\end{equation}
Every appended block from \(R(W_{11})\) on contains that entire block,
which contains all five letters. These appended copies occupy disjoint
positions. Reading the first 260 letters gives the asserted first
positions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:end}]
The last letter is three in \(B\), four in \(E\), and one otherwise.
Each transition with \(p>0\) reduces \(p\) by one.
From \(A(u,s)\) one reaches \(E(s+2u)\) in \(2u+4\) steps.
The successor of \(E(s)\), of depth \(d=2s+8\), is \(A(s+2,0)\).
The next return is therefore to \(E(2s+4)\) after \(d+1\) steps,
with depth \(2d\). The first such state after generation 12 is \(E(0)\)
at 16. This is \(t_3\), with depth \(8\). A visit at \(t_k\) with
depth \(2^k\) therefore gives another at
\(t_k+2^k+1=t_{k+1}\) with depth \(2^{k+1}\). Reading the successive types gives the stated blocks.
The first fifteen generations supply the remaining cases.
\end{proof}

\section{Exact formulas for counts and length}\label{sec:counts}

Put \(\Delta f(n)=f(n+1)-f(n)\), \(E_i(n)=\ind{e_n=i}\) and
\(a_k=t_k-2=2^k+k+3\). Use \(\binom bu=0\) for \(u<0\) or \(b<u\),
including negative \(b\). In this section a row statistic with
arguments \(n,j\) is taken on \(X_j\) at generation \(n\).

The first three joins are plain, so taking three forward differences
of a letter count takes us to row three. The next join can change
that count. We first compute the corrections for twos and fours.
They will also account for the low rows in the formulas for \(C_5(n)\)
and \(L_n\) in Theorem~\ref{thm:exact}.

\subsection{Even letters}
\begin{proposition}\label{prop:even}
For \(n\ge3\) we have
\begin{align}
 \Delta^4 C_2(n)&=E_4(n+4),\nonumber\\
 \Delta^4 C_4(n)&=E_3(n+3)+E_4(n+4)-E_4(n+3),\label{eq:even}\\
 C_2(n)&=1+(n-3)+\binom{n-3}{2}
                  +\sum_{k\ge2}\binom{n+1-a_k}{3}.\label{eq:two}
\end{align}
If \(n=a_k+x\) with \(0\le x\le2^k,\ k\ge2\), put \(D=4C_4+6C_2\).
Then
\begin{align}
 \Delta^3 C_2(n)&=k-1+\ind{x=2^k},\nonumber\\
 \Delta^3 D(n)&=2n-8-2(x\bmod 2)+6\ind{x=2^k},\nonumber\\
 \Delta^2 D(n)&=n^2-10n+23+7k+(x\bmod 2).\label{eq:coupled}
\end{align}
\end{proposition}

\begin{proof}
For \(n\ge12\) the joins through level two are plain, so
\(\Delta^3 C_i(n)=C_i(n,3)\). The last letter of \(X_j\) is \(e_{n+j}\)
for \(0\le j\le d\) by tag shifting. Row four has no two and contributes
\(E_4(n+4)\) fours. The edits in the join at level three, indexed by
the tag at level two, are
\[
 \btag a\colon \word{31}\mapsto\word4,\quad
 \btag c\colon \word{11}\mapsto\word2,\quad
 \btag d\colon \word{41}\mapsto\word5
\]
with no change for \(\btag b,\btag e\). In \eqref{eq:states}
these first three cases are equivalent respectively to \(e_{n+3}=3\),
\(e_{n+4}=4\), \(e_{n+3}=4\). This proves \eqref{eq:even}.
Direct calculation gives the remaining cases \(3\le n<12\) and
the initial values of \(C_2,C_4\) for \(3\le n\le6\), namely
\((1,2,4,7)\) and \((0,0,0,0)\).
The fourth difference of the \(k\)-th summand in \eqref{eq:two}
is \(\ind{n+2=a_k}\), which proves that formula.

For the last identities, start with \(\Delta^3 C_2(9)=1\),
\(\Delta^3 D(9)=10\), \(\Delta^2 D(9)=28\).
By Theorem~\ref{thm:end},
\[
 E_4(n+3)=\ind{x=2^k},\quad E_4(n+4)=\ind{x+1=2^k},\quad
 E_3(n+3)=\ind{x\ {\rm odd},\,x+1<2^k}.
\]
Substitution in \eqref{eq:even} verifies the two third differences
by induction, including the step from \(x=2^k\) to \(x=0\) in the
next block. Taking the difference of the proposed second difference
gives the third. At a block boundary \(7k\) increases by seven and the
parity term remains zero.
\end{proof}

\subsection{One correction bit}\label{sec:bit}
For \(n\ge12\) write \(K=K(n)=\max\{k\ge2:a_k\le n\}\).
Let \(s_n=d+4\) for types \(A,D\), and \(s_n=d+5\) for the other types.
Then
\begin{equation}\label{eq:height}
 s_n=n-K(n),\qquad d=n-\log_2 n+O(1).
\end{equation}
Indeed \(s_{12}=10\), and \(s_n\) increases by one except at a
transition to \(C\), when it stays constant. Such a transition lands
two steps before a visit to \(E\), precisely at \(a_k\) for \(k\ge3\).
For \(k\ge3\) we call \(2^k\) a \emph{scale} and \(a_k\) its
\emph{birth}, the generation when that scale first contributes to
the sum below. The depth at \(a_k\) is \(2^k-2\). Thus the active
scales at generation \(n\) have indices \(3\le k\le K(n)\).

For \(4\le j\le d\) the rule in the introduction can be written
in terms of the tags. In \eqref{eq:states} the top row ends in
\(\word{11}\) exactly in types \(A,D\), and the only tag ending
in a three is \(\btag b\). Thus \(\beta(n,j)=1\) precisely when
\(X_j\) has tag \(\btag b\) and \(j\) is odd for types \(A,D\)
or even for types \(B,C,E\). Otherwise \(\beta(n,j)=0\). Put
\[
 H(n,j)=C_5(n,j)+\beta(n,j).
\]
Beyond column \(d\) we use auxiliary entries. Append three ones
for \(C\), a single one for \(D,E\), and no ones for \(A,B\).
Fill the remaining columns with zeros.

We can now recover the first line of the table in the introduction
without computing any words at generation 14. The first birth occurs
at \(a_3=t_3-2=14\), so we add one to each adjacent sum in columns
4 through \(2^3+1=9\). In these six columns we obtain
\[
\begin{array}{l@{\qquad}rrrrrr}
\toprule
 j&4&5&6&7&8&9\\ \midrule
 H(13,j)&5&1&0&0&0&0\\
 H(13,j)+H(13,j+1)&6&1&0&0&0&0\\
 \text{Added at the birth}&1&1&1&1&1&1\\ \midrule
 H(14,j)&7&2&1&1&1&1\\ \bottomrule
\end{array}
\]
The depth at generation 14 is six, so the last three ones are
auxiliary. The first entry, \(7\), is the same corrected count
we obtained from the six fives and the final three in \(X_4\).
At generation 15 ordinary addition resumes.

Each unit added at \(a_k\) contributes to its own column and
the column to its left at the next step, as long as the columns
are at least four. To reach column \(j\ge4\) from column \(j+u\)
in \(b=n-a_k\) steps, choose the \(u\) steps on which to move
left and stay in place on the others. There are \(\binom bu\)
choices. Summing over the starting columns \(j\) through \(2^k+1\)
and then over births gives the following sum. We also define it
for \(0\le j<4\) for use with the first four levels.
\begin{equation}\label{eq:J}
 J(n,j)=\sum_{\substack{k\ge3\\a_k\le n}}
    \ \sum_{u=0}^{2^k+1-j}\binom{n-a_k}{u}.
\end{equation}
Empty sums are zero. In particular \(J(n,0)\) has one truncated
binomial sum per active power of two.

\begin{lemma}\label{lem:pascal}
For \(n\ge12,\,j\ge4\),
\begin{align}
 H(n+1,j)&=H(n,j)+H(n,j+1)+
   \sum_{k\ge3}\ind{n+1=a_k}\ind{j\le 2^k+1},\label{eq:pascal}\\
 H(n,j)&=J(n,j)+(n-8)\ind{j=4}+\ind{j=5}.\label{eq:H}
\end{align}
\end{lemma}
\begin{proof}
For \(j<d\) no five is deleted. Let \(v\) be the number of fives
inserted at that level, and let \(I\) indicate a transition to \(C\).
The equality to check is
\[
 v+\beta(n+1,j)=\beta(n,j)+\beta(n,j+1)+I.
\]
Read the two old tags consecutively in \eqref{eq:states}. The second
becomes the new tag. In the scan of Table~\ref{tab:joins}, \(v=1\)
only at \(X(5)\) and \(T(5)\). Substitution verifies the equality for
each initial and terminal part of the scan and for both letters of
each repeated pair. For example, in \(A\) before the special tags an
even \(\btag a\) with \(U(1)\) is followed by an odd \(\btag b\).
The old bits are \(0,1\), and the new bit at the even level is one.
At the following odd level \(T(5)\) supplies the five and the new
bit is zero. At \(B(0,s)\to C(s)\) the additional unit appears at
every internal level.

For clarity, the following table records the entire check starting
at the old depth \(d\). Each string gives successive \(H\)-values
from \(d\) on, with zeros suppressed at the right.
\[
\begin{array}{c|cccccc}
\text{transition}& A\to B&B\to A&B\to C&C\to D&D\to E&E\to A\\\hline
\text{old}&0&0&0&1111&21&31\\
\text{new}&0&0&1111&2221&31&41
\end{array}
\]
The new strings follow by applying the indicated final joins in
\eqref{eq:transitions}. In the \(B\to C\) column the extra ones end at
\(d+3=2^k+1\). This proves \eqref{eq:pascal}.
Pascal's identity gives precisely the same recurrence for \(J\),
including the new row of ones at \(a_k\). At \(n=12\),
\(J=0\) and \(H\) starting at level four is \(4,1,0,\ldots\).
Propagating this difference proves \eqref{eq:H}.
\end{proof}

\subsection{The companion length formula}
Let \(\fib_0=0,\ \fib_1=1\) denote the start of the Fibonacci sequence.
Define
\begin{align}
 T(n,j)&=\fib_{s_n+1-j}+\sum_{i\ge0}\fib_i J(n,j+i),
      && 0\le j\le d,\label{eq:T}\\
 \ell(n,j)&=|X_j|-1+\ind{j\ {\rm odd}}+\gamma(\text{tag of }X_j)-2\beta(n,j),
      &&4\le j\le d,\label{eq:ell}
\end{align}
where \(\gamma(\btag b)=\gamma(\btag e)=1,\ \gamma(\btag d)=-1\)
and the other two values vanish.

\begin{lemma}\label{lem:fib}
For \(n\ge12,\ 4\le j\le d\) we have
\[
 \ell(n,j)=2T(n,j)+\ind{j=4}.
\]
\end{lemma}
\begin{proof}
If the join at \(j\) deletes \(i,k\) letters and inserts \(w\)
containing \(v\) fives, the same scan as above gives
\[
 |w|-i-k+2v=-1+\gamma(\text{tag of }X_j)+\ind{j+1\ {\rm odd}}
       \qquad(4\le j<d).
\]
Combining this with the bit equality proves
\(\ell(n+1,j)+2I=\ell(n,j)+\ell(n,j+1)\).
For every \(0\le j<d\) we also have
\[
 T(n+1,j)+I=T(n,j)+T(n,j+1).
\]
Indeed the existing sums obey Pascal addition. In the absence of a
birth the leading term obeys Fibonacci addition. At a birth,
\(s_n=d+5\) stays fixed and the new contribution is
\(\sum_{i=0}^{d+3-j}\fib_i=\fib_{s_n-j}-1\), as needed.

For \(n=12\) the identity is read off the three rows \(4,5,6\).
For the boundary in the induction, \(d\le j\le d_{\rm new}\), the
sum in \(T(n+1,j)\) has at most the first five positive weights
\(1,1,2,3,5\), since \(J=H\) here and \(H\) vanishes past
\(d_{\rm new}+3\). Using the preceding table of \(H\)-values and the
explicit final words gives the identity directly. The two recurrences
now propagate it at every interior level, with the extra unit at four
unchanged.
\end{proof}

\subsection{The first four levels}
Let \(S\) be the forward shift on functions of \(n\) and put
\begin{align*}
 P_5(b)&=1+4\binom b1+3\binom b2+2\binom b3+\binom b5,\\
 P_L(b)&=-100-32\binom b1-5\binom b2+2\binom b3+\binom b4,\\
 V&=(S+S^{-1})C_4+
   (2S^{-2}-S^{-1}+4-4S+2S^2)C_2.
\end{align*}

\begin{theorem}\label{thm:exact}
The exact counts and lengths satisfy
\begin{align}
 C_5(n)&=J(n,0)+P_5(n-8)-C_4(n+1)-\Delta^3 C_2(n-1)
           && (n\ge8),\label{eq:fiveexact}\\
 L_n&=2T(n,0)+P_L(n-12)+V(n) && (n\ge12).\label{eq:Lexact}
\end{align}
Consequently \(C_5(n)=J(n,0)+O(n^5)\) and \(L_n=2T(n,0)+O(n^4)\).
\end{theorem}
\begin{proof}
We compare \(C_5(n)\) with \(J(n,0)\) and \(L_n\) with \(2T(n,0)\).
In each case four forward differences bring the comparison down to
the rows covered by Lemmas~\ref{lem:pascal} and~\ref{lem:fib}.
Once the fourth differences agree, four consecutive values fix the
sequence. We check the earlier generations separately.

Take \(n\ge12\). At level four \(\beta(n,4)=E_3(n+4)\),
as the five tag strings show. At level three we insert a five exactly
when \(e_{n+3}=4\). Thus
\[
 \Delta^4 C_5(n)=J(n,4)+n-8-E_3(n+4)+E_4(n+3).
\]
In the first four levels \(J\) satisfies
\(\Delta J(n,j)=J(n,j+1)+E_4(n+3)\). In particular
\[
 \Delta^4 J(n,0)=J(n,4)+2E_4(n+4)-2E_4(n+5)+E_4(n+6).
\]
By \eqref{eq:even}, the fourth difference of
\(C_5(n)-J(n,0)+C_4(n+1)+\Delta^3 C_2(n-1)\) is \(n-8\).
This agrees with that of \(P_5(n-8)\). Direct substitution at
\(8\le n\le15\) proves \eqref{eq:fiveexact}.

For the length put \(B(n,j)=|X_j|-2T(n,j)\). At \(0\le j\le2\)
we have \(\Delta B(n,j)=B(n,j+1)+2E_4(n+3)\). At three,
Lemma~\ref{lem:fib} and the edits in the proof of
Proposition~\ref{prop:even} give
\begin{align*}
 \Delta B(n,3)={}&1+E_3(n+4)-E_4(n+4)+E_4(n+5)\\
  &+E_3(n+2)+E_4(n+2)+2E_4(n+3).
\end{align*}
Each of the three preceding rows contributes the same correction
\(g(n)=2E_4(n+3)\). Substituting successively for those rows gives
\[
 \Delta^4 B(n,0)=\Delta B(n,3)+(\Delta+\Delta^2+\Delta^3)g(n).
\]
Expanding \(\Delta=S-1\) now gives
\[
 \Delta^4 B(n,0)=1+(S^4+S^2)E_3+(S^2+3S^4-3S^5+2S^6)E_4
\]
at \(n\). By \eqref{eq:even} the right side is \(1+\Delta^4 V(n)\).
Since \(\Delta^4P_L=1\), checking \(12\le n\le15\) finishes the
induction. Bounded fourth differences give the two error estimates.
\end{proof}

\subsection{The shared oscillation}
For \(\theta=t-\lfloor t\rfloor\) define the periodic function
\begin{equation}\label{eq:osc}
 P(t)=-1-\theta-6\,2^{-\theta}+4\,4^{-\theta}-\frac87\,8^{-\theta}.
\end{equation}
It is Lipschitz, since the endpoint values match and the derivative
on each open interval is bounded uniformly.
\begin{corollary}\label{cor:even}
As \(n\to\infty\),
\begin{align}
 C_2(n)&=\frac{n^3}{6}\bigl(\log_2 n+P(\log_2 n)\bigr)+O(n^2\log^2 n),
 \label{eq:Ctwo}\\
 C_4(n)+\tfrac32 C_2(n)&=\frac{n^4}{48}-\frac{n^3}2+O(n^2\log n),
 \label{eq:Cfour}\\
 \Delta C_2(n)&=O(n^2\log n),\qquad
 \Delta C_4(n)=\frac{n^3}{12}+O(n^2\log n).\label{eq:dC}
\end{align}
\end{corollary}
\begin{proof}
Let \(K_0=\lfloor\log_2 n\rfloor,\ M=2^{K_0}\).
Replace \(6\binom{n+1-a_k}{3}\) in \eqref{eq:two} for \(2\le k\le K_0\)
by \((n-2^k)^3\). Changing each of the three nonnegative factors by at
most \(k+4\) costs at most \(3(k+4)n^2\), even when truncation is needed.
Expanding and summing the three geometric progressions gives
\[
 6 C_2(n)=(K_0-1)n^3-6n^2M+4nM^2-\tfrac87 M^3+O(n^2\log^2 n),
\]
which is \eqref{eq:Ctwo}. The third difference of \(C_2\) is
\(O(\log n)\). By \eqref{eq:coupled}, the second difference of
\(12D(n)-n^4+24n^3\) equals \(406+84k+12(x\bmod2)\).
Summing these estimates yields the two remaining formulas.
\end{proof}

\subsection{A generating function for the fives}
An alternative form of \eqref{eq:fiveexact} eliminates the even counts.
Put \(y=z/(1-z)\) and
\[
 D_0(z)=\frac{z^{12}(1-z+z^2+z^3)}{(1-z)^6(1+z)},\qquad
 P_0(z)=\frac{z^4(1+z^2+z^3)}{(1-z)^4(1+z)}.
\]
\begin{proposition}\label{prop:gf}
In the ring of formal power series over the integers,
\begin{equation}\label{eq:gf}
 \sum_{n\ge1}C_5(n)z^n
 =D_0(z)+\sum_{k\ge3}z^{2^k+k}
   \left(P_0(z)+\frac{z^5}{(1-z)^3}\sum_{i=0}^{2^k-1}y^i\right).
\end{equation}
\end{proposition}

\begin{proof}
Let \(f_n=C_5(n)-J(n,0)\), extending both sequences by zero for \(n\le0\),
and put \(Z(z)=\sum_{k\ge3}z^{a_k}\).
We first verify
\begin{equation}\label{eq:filter}
 (1-z)^4(1+z)\sum_{n\ge1}f_n z^n
 =\frac{z^{12}(1-z+z^2+z^3)}{(1-z)^2}
      +(-1+2z+z^2+z^4)Z(z).
\end{equation}
For \(n\ge17\) the coefficient on the left is
\(\Delta^4 f_{n-4}+\Delta^4 f_{n-5}\). The proof of
Theorem~\ref{thm:exact} gives
\[
 \Delta^4 f_i=i-8-E_3(i+4)+E_4(i+3)
              -2E_4(i+4)+2E_4(i+5)-E_4(i+6).
\]
By the last-letter blocks,
\(E_3(n-1)+E_3(n)+E_4(n-1)+E_4(n)+E_4(n+1)=1\).
Hence the sum of the differences is
\[
 2n-26-E_4(n+2)+2E_4(n+1)+E_4(n)+E_4(n-2),
\]
as on the right of \eqref{eq:filter}. The coefficients below degree
17 agree by direct calculation.

For a single scale \(m=2^k\) in \(J(n,0)\), the series is
\(z^{a_k}\sum_{i=0}^{m+1}y^i/(1-z)\) by the binomial series.
The first two terms give \(z^{a_k}/(1-z)^2\). Add this to the
contribution of \(z^{a_k}\) from \eqref{eq:filter} after division
by \((1-z)^4(1+z)\). The result is \(z^{m+k}P_0(z)\).
The remaining \(m\) terms give the inner sum in \eqref{eq:gf}.
\end{proof}

\subsection{Computing all five counts}
There is no need to construct \(W_n\) or to retain a whole column of
the stack. When the scale \(2^k\) first contributes at \(a_k\),
start a partial sum \(S_b=\sum_{i=0}^J\binom bi\) with \(b=0\).
Here \(J=2^k+1\) is the cutoff for this one scale. Its sum \(S_b\)
at \(b=n-a_k\) is one summand of \(J(n,0)\) in \eqref{eq:J}.
Maintain \(S_b\) and its last term using
\[
 S_{b+1}=2S_b-\binom bJ,\qquad
 (b+1-J)\binom{b+1}J=(b+1)\binom bJ.
\]
The last term is zero below \(J\) and one at \(J\).
Summing over the active scales gives \(J(n,0)\). The polynomial
\((1-z)^4(1+z)\) in \eqref{eq:filter} has constant term one.
Thus its coefficient equation in degree \(n\) determines the residual
\(f_n\) from the five preceding residuals and the right side.
Add \(f_n\) to \(J(n,0)\) to recover \(C_5(n)\).
Use \eqref{eq:even} for twos and fours. To recover the length and
the remaining counts, let \(p_n\) count adjacent pairs of non-ones
in \(X_1\), with equal pairs counted twice.

\begin{proposition}\label{prop:stream}
For \(n\ge12\), writing \(D_i=\Delta C_i(n)\), we have
\begin{align*}
 p_{n+1}&=p_n+\ind{e_{n+1}\ne1},\\
 L_{n+2}&=L_{n+1}+L_n-2D_5+D_2-D_4-p_{n+1},\\
 2D_3&=2L_n-L_{n+1}-D_2-3D_4-4D_5.
\end{align*}
\end{proposition}
\begin{proof}
The first two transformed rows begin with a two. The second has
isolated non-ones. The first ends in \(e_{n+1}\in\{1,3,4\}\).
Their plain join therefore gives the first equality.
In \(X_1\) there are \(M=D_2+D_3+D_4+D_5\) non-ones.
Count two potential changes for each non-one, one on either side.
An adjacent pair of non-ones contributes only one change if the
letters differ and none if they agree. This subtracts \(p_n\).
The initial two has no left neighbor, and a final non-one has no
right neighbor. Adding one to the number of changes gives the
number of runs, so
\[
 |X_2|=1+2M-p_n-1-\ind{e_{n+1}\ne1}=2M-p_{n+1}.
\]
Summing the run lengths gives
\(L_n=|X_1|+D_2+2D_3+3D_4+4D_5\).
Use \(|X_1|=\Delta L_n,\ |X_2|=\Delta^2 L_n\) to conclude.
\end{proof}

The starting values are \(p_{12}=4,\ L_{12}=260,\ L_{13}=416\),
\(C_3(12)=16\). The first four differences, starting at order zero,
at \(n=12\) are \((50,16,5,1)\) for twos and \((23,18,8,2)\)
for fours. Subtract the other four counts from \(L_n\) to get
\(C_1(n)\).

The Lean function \texttt{RunAppend.Streaming.histogram} implements
this recurrence. Starting at generation 12, its state consists of
25 integers and one record of four integers for each active scale.
Each record stores \(b,J,S_b,\binom bJ\). To track births we store the
current \(2^K\) and \(x=n-a_K\), incrementing \(x\) or doubling
\(2^K\) and resetting \(x\) to zero. This avoids a search for the
latest birth. At generation \(n\ge12\) the number of records is
\(K(n)-2\le\lf{\log_2 n}\). Through that generation the counter
updates at most \((n-12)\lf{\log_2 n}\) existing records.
Each update and each summand in the readout take a bounded number of
arithmetic operations. This gives \(O(n\log n)\) operations and
\(O(\log n)\) live integers. These are not fixed-width registers.
In particular, by Theorem~\ref{thm:length}, the number of binary
digits of \(L_n\) is \(1+\lf{\log_2 L_n}
=\alpha(n-\log_2 n)+O(1)\).

\section{Gaussian peaks and the length profile}\label{sec:profiles}

Let \(\nd(y)=e^{-y^2/2}/\sqrt{2\pi}\) and
\(\Phi(y)=\int_{-\infty}^y\nd(t)\,\dd t\) be the density and
distribution function of the standard normal law. We shall see why
the curves in Figure~\ref{fig:growth}(a) and (b) change together.

At scale \(m=2^k\) the binomial variable has \(b=n-a_k\) trials
and success probability \(q=\phi^{-2}\). Its mean \(bq\) grows by
\(q\) per generation. The real solution of \(bq=m\) gives the
center in \eqref{eq:parameters},
\[
 n_k=a_k+m/q=(1+\phi^2)m+k+3.
\]
At this center the variance formula \(bq(1-q)\) gives \(mr\).
Dividing the standard deviation by the rate \(q\) converts it to
a width of \(\sqrt{mr}/q=\phi^{3/2}\sqrt m=\sigma_k\) generations.

The centers roughly double from one peak to the next, while the
widths grow by a factor of \(\sqrt2\). For each sufficiently large
\(n\), choose a scale and define the displacement \(y\) by
\begin{equation}\label{eq:window}
 m=2^k,\qquad 2.7m\le n\le5.5m,\qquad
 y=\frac{n-n_k}{\sigma_k}.
\end{equation}
We allow a small overlap, so the same scale can be used for
any bounded number of consecutive generations. In this range we
divide both counts by \(\phi^{n-k}\). Since \(m^\alpha=\phi^k\),
multiplying the resulting length by \((n/m)^\alpha\) gives the
normalization in Figure~\ref{fig:growth}(a).

\begin{theorem}\label{thm:profiles}
Uniformly in \eqref{eq:window}, as \(k\to\infty\),
\begin{align}
 \phi^{k-n} C_5(n) &= \frac{\sqrt\phi}{\sqrt m}\nd(y)+O(m^{-1}),
       \label{eq:Fprofile}\\
 \phi^{k-n} L_n &= \frac{2}{\sqrt5}\bigl(\phi^2-\Phi(y)\bigr)+O(m^{-1/2}).
       \label{eq:Lprofile}
\end{align}
\end{theorem}

Figure~\ref{fig:peaks} aligns the rescaled counts at \(y=0\).
The percentage in Figure~\ref{fig:frequency} peaks slightly later
because the rescaled length in \eqref{eq:Lprofile} is decreasing
there. Theorem~\ref{thm:sharp} gives the limiting displacement.

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{peaks.pdf}
\caption{The rescaled count \(\sqrt m\,\phi^{k-n}C_5(n)\) for
\(m=64\) and \(m=1024\). At \(k=10\) the curve nearly coincides
with the dashed Gaussian limit \(\sqrt\phi\,\nd(y)\).}
\label{fig:peaks}
\end{figure}

\subsection{The binomial probabilities}
For the first estimate in Theorem~\ref{thm:profiles} we need the
probability of a single value. For the second we need a cumulative
probability. We reduce both to the same scale and estimate the mass
there. We can then sum the estimate over the number of trials to
obtain the cumulative probability.
For nonnegative \(b,m\) put
\[
 p_b(u)=r^{b+u}\binom bu=\binom bu q^u r^{b-u},\qquad
 A_b(m)=\sum_{u=0}^{m}p_b(u),\qquad
 B_b(m)=r^{b+m+3}\sum_{u=0}^{m+1}\binom bu.
\]
In expressions with \(u>b\) the mass is zero. The identity \(r+q=1\)
makes \(p_b\) a binomial probability mass function. Directly,
\begin{equation}\label{eq:smooth}
 B_b(m)=\sum_{u=0}^{m+1}r^{m+3-u}p_b(u),\qquad
 r^n J(n,0)=\sum_{i=3}^{K(n)} r^i B_{n-a_i}(2^i).
\end{equation}
The other statistic involves cumulative probabilities. We claim
\begin{equation}\label{eq:cdfL}
 r^n L_n=\frac{2}{\sqrt5}\left(\phi r^{K(n)}
      +\sum_{i=3}^{K(n)}r^i A_{n-a_i}(2^i)\right)
       +O\bigl(r^n(J(n,0)+n^4)\bigr).
\end{equation}
Indeed in \eqref{eq:T}, the contribution to the sum at \(j=0\)
from the scale \(M=2^i\), with \(b=n-a_i\), is
\[
 \sum_{u=0}^M \binom bu
      \sum_{j=0}^{M+1-u}\fib_j
   =\sum_{u=0}^M \binom bu\,(\fib_{M+3-u}-1).
\]
The omitted index \(M+1\) gives zero. Binet's formula gives
\(\abs{\fib_j-\phi^j/\sqrt5}\le1\). Multiplication by \(r^n\)
therefore gives \(r^i A_b(M)/\sqrt5\) up to twice the corresponding
term in \eqref{eq:smooth}. The leading Fibonacci number in
\eqref{eq:T} contributes \(\phi r^{K(n)}/\sqrt5+O(r^n)\) by
\eqref{eq:height}. This proves \eqref{eq:cdfL} by \eqref{eq:Lexact}.

\subsection{Reduction to a single scale}
For \(z>0\) the generating polynomial of \(p_b\) is \((r+qz)^b\).
Taking \(z=1/2\) on the left of a cutoff and \(z=2\) on its right gives
\begin{align*}
 A_b(M)&\le 2^M(r+q/2)^b\le 0.97^b && (4M\le b),\\
 1-A_b(M)&\le 2^{-M}(r+2q)^b\le 0.97^M && (b\le 2M).
\end{align*}
Also \(B_b(M)\le A_b(M+1)\), and for \(b\le 2M\) the full
binomial sum gives \(B_b(M)\le r^{M+3}(2r)^b\le0.97^M\).

For \(i<k\) in \eqref{eq:window}, \(b=n-a_i\ge4(2^i+1)\)
and \(b\ge m\) when \(k\ge8\). For \(i>k\) already present,
\(b\le 2\cdot2^i\). Thus in \eqref{eq:smooth} all scales other
than \(k\) give exponentially small contributions. In \eqref{eq:cdfL}
replace \(A_b(2^i)\) by zero for \(i<k\) and by one for \(i>k\).
Since \(1-r=r^2\), the leading term \(\phi r^{K(n)}\) equals
\(\sum_{i>K(n)}r^i\). It supplies exactly the missing tail after
the terms \(r^i\) with \(k<i\le K(n)\). Their combined contribution
is \(\sum_{i>k}r^i=\phi r^k\). All replacement errors remain
exponentially small after multiplication by \(\phi^k\le m\).
With \(b=n-a_k\) we have reduced the problem to
\begin{align}
 \phi^{k-n}C_5(n) &= B_b(m)+O(e^{-\delta m}),\nonumber\\
 \phi^{k-n}L_n &=\frac{2}{\sqrt5}\bigl(\phi+A_b(m)\bigr)
                     +O(B_b(m)+e^{-\delta m})\label{eq:single}
\end{align}
for some \(\delta>0\). Here \(1.6m\le b\le4.5m\) and
\(y=(b-\phi^2 m)/\sigma_k\).

\subsection{A weighted local limit estimate}
We will sum errors as \(b\) varies over an interval of length
comparable to \(m\). The weight \(1/(1+y_b^2)\) makes their sum
comparable to a sum over just \(O(\sqrt m)\) central terms.
\begin{lemma}\label{lem:local}
Write \(y_b=(b-\phi^2m)/(\sigma\sqrt m)\). Uniformly for
\(3/2\le b/m\le6\) and \(m\ge1\),
\begin{equation}\label{eq:local}
 \left|\sqrt m\,p_b(m)-\sqrt\phi\,\nd(y_b)\right|
      \le \frac{C}{\sqrt m(1+y_b^2)}
\end{equation}
for an absolute constant \(C\).
\end{lemma}
\begin{proof}
For \(t=b/m,\ \tau=\phi^2\) put
\[
 I(t)=(t+1)\log\phi-t\log t+(t-1)\log(t-1),\qquad
 H(t)=\tfrac12\log\frac{t}{2\pi(t-1)}.
\]
Stirling's estimate gives
\begin{equation}\label{eq:stirling}
 \log(\sqrt m\,p_b(m))=H(t)-mI(t)+O(1/m).
\end{equation}
For precision, the error in
\(\log(n!)=(n+\tfrac12)\log n-n+\tfrac12\log(2\pi)+\epsilon_n\)
satisfies \(0\le\epsilon_n\le1/(12n)\) for \(n\ge1\).
In the formal proof we sum the bound
\(\epsilon_n-\epsilon_{n+1}\le1/(12n(n+1))\) from the Stirling
development in mathlib and use the limit \(\epsilon_n\to0\).

Now \(I(\tau)=I'(\tau)=0\), \(I''(t)=1/(t(t-1))\), and
\(I''(\tau)=\sigma^{-2}\). On the compact interval in the lemma,
\(I(t)\ge(t-\tau)^2/81\) by the lower bound on \(I''\).
Both \(I''\) and \(H\) are Lipschitz there. Thus, with
\(z=\sqrt m(t-\tau)=\sigma y_b\),
\[
 |mI(t)-y_b^2/2|=O(|z|^3/\sqrt m),\qquad
 |H(t)-H(\tau)|=O(|z|/\sqrt m).
\]
Since \(e^{H(\tau)}=\sqrt{\phi/(2\pi)}\), the two log masses in
\eqref{eq:local} differ by \(O((1+|z|)^3/\sqrt m)\). Both are bounded
above by a constant minus \(z^2/81\). Apply the mean value theorem to
the exponential and use boundedness of
\((1+|z|)^5\exp(-z^2/81)\).
\end{proof}

\subsection{Removing the smoothing}
We first show that whenever \(3j\le2b,\ j\ge1\),
\begin{equation}\label{eq:nearMass}
 j\,|p_b(j)-p_b(j-1)|=O(1).
\end{equation}
For \(b\le6j\) the exact identity
\[
 (b-j+1)(p_b(j)-p_b(j-1))=(b-\phi^2 j+1)p_b(j)
\]
reduces this to Lemma~\ref{lem:local} with \(m=j\). For \(b>6j\)
use \(A_b(j)\le0.97^b\). Let
\(U_j=r^{b+j+2}\sum_{u=0}^j\binom bu\). Then
\(U_j=rU_{j-1}+qp_b(j)\), with \(U_0=q p_b(0)\).
Subtract \(p_b(j)\) and use \eqref{eq:nearMass} to get
\[
 j|U_j-p_b(j)|\le r\,\frac{j}{j-1}(j-1)|U_{j-1}-p_b(j-1)|+O(1)
       \qquad(j\ge2).
\]
The coefficient is below \(0.8\) for \(j\ge5\), and both quantities
inside the absolute value are in \([0,1]\) at the initial indices.
Hence \(j|U_j-p_b(j)|=O(1)\).
Applying this at \(m+1\) and using \eqref{eq:nearMass} again yields
\[
 B_b(m)=U_{m+1}=p_b(m)+O(1/m).
\]
This proves \eqref{eq:Fprofile}.

\subsection{Summing in generation time}
Pascal addition gives \(A_{b+1}(m)-A_b(m)=-q p_b(m)\). Write
\(h=1/(\sigma\sqrt m)\), so \(y_{b+1}=y_b+h\). Since
\(q\sqrt\phi=1/\sigma\), the main term in this difference is
\(-h\nd(y_b)\). Also
\[
 |\Phi(x+h)-\Phi(x)-h\nd(x)|=O\left(\frac{h^2}{1+x^2}\right)
\]
because \((1+x^2)|\nd'(x)|\) is bounded and \(1+x^2\) changes by at
most a factor of three over a unit interval. Consequently, for
\(D_b=\sqrt m(A_b(m)+\Phi(y_b)-1)\), Lemma~\ref{lem:local} gives
\[
 |D_{b+1}-D_b|\le C\,\frac{h}{1+y_b^2}
     \le 3C\bigl(\arctan y_{b+1}-\arctan y_b\bigr).
\]
For \(b\le2m\), \(1-A_b(m)\le0.97^m\) and
\(y_b\le-\sqrt m/4\). The elementary inequality
\((-x)\Phi(x)\le\nd(x)\) for \(x<0\), obtained by integrating
\(\nd'(t)=-t\nd(t)\), gives \(D_b=O(1)\) there.
Summing the last display from \(2m\) keeps \(D_b\) bounded up to
\(6m\). Thus \(A_b(m)=1-\Phi(y_b)+O(m^{-1/2})\).
Equation~\eqref{eq:single} and \(\phi+1=\phi^2\) prove
\eqref{eq:Lprofile}, completing the proof of Theorem~\ref{thm:profiles}.

\section{The range of growth rates}\label{sec:limits}
For the length, the main term in Theorem~\ref{thm:profiles}
stays bounded away from zero after rescaling. We can therefore read
off the growth of \(L_n\) throughout a doubling cycle. For the fives,
the Gaussian term becomes too small between peaks to determine even
the exponential rate there.

Write \(\Cl(u_n)\) for the set of subsequential limits of \(u_n\).

\begin{theorem}\label{thm:length}
Put \(A=2\phi c^\alpha/\sqrt5\). Then
\begin{equation}\label{eq:lengthrange}
 L_n\asymp\phi^n n^{-\alpha},\qquad
 \Cl(n^\alpha r^n L_n)=[A,\phi A],\qquad
 L_{n+1}/L_n=\phi+O(n^{-1/2}).
\end{equation}
For \(L_{n-1}<N\le L_n\) we have
\begin{equation}\label{eq:inverse}
 h=\log_\phi N,\qquad n=h+\log_2 h+O(1).
\end{equation}
\end{theorem}
\begin{proof}
Take \(m=2^k\) in \eqref{eq:window}, restricting \(n<5.4m\).
Since \(m^\alpha=\phi^k\), the normalized length is
\[
 (n/m)^\alpha\left(\frac2{\sqrt5}(\phi^2-\Phi(y))+O(m^{-1/2})\right).
\]
The main term in parentheses is bounded away from zero. Increasing \(n\)
by one changes \(y\) by \(1/\sigma_k\) and keeps us in the
original window. This gives both the order and the ratio estimate.
Taking logarithms gives \(h=n-\log_2 n+O(1)\), hence \(h\sim n\)
and \eqref{eq:inverse}.

Pass to a subsequence with \(n/m\to t\). If \(t>c\), the limit is
\(2\phi t^\alpha/\sqrt5\). If \(t<c\), it is
\(2\phi(2t)^\alpha/\sqrt5\). In each case the argument of the power
lies in \([c,2c]\). At \(t=c\) every limit is in the claimed interval.
Conversely for any real \(u\) take
\(n=\lf{n_k+u\sigma_k}\). This gives \(y\to u\), so the
limits fill the open interval. The set of limits is closed.
\end{proof}

\subsection{Between consecutive peaks}
In a trough the error bound in \eqref{eq:Fprofile} can exceed the
main term by an exponential factor. We return to the exact count
and compare the contributions from the two neighboring peaks.
Here we choose \(k\) so that \(n\) lies between the leading terms
\(c\,2^k\) and \(c\,2^{k+1}\) of \(n_k\) and \(n_{k+1}\). This choice may
differ from the one in \eqref{eq:window}. Write
\begin{equation}\label{eq:bracket}
 m=2^k,\qquad t=n/m,\qquad c\le t<2c,\qquad
 B_{n,i}=\sum_{j=0}^{2^i+1}\binom{n-a_i}{j}.
\end{equation}
Thus \(J(n,0)=\sum_{i\ge3}B_{n,i}\). Define
\[
 E(u)=u\log u-(u-1)\log(u-1)\quad(u>1),\qquad
 G(t)=
 \begin{cases}
 (t-1)\log 2/t & 1\le t\le3,\\
 E(t-1)/t & t\ge3.
 \end{cases}
\]
Set \(M(t)=\max\{G(t),G(t/2)\}\) for \(t\ge2\).

\begin{theorem}\label{thm:trough}
There is a unique \(\lambda\in[c,2c]\) with \(G(\lambda)=G(\lambda/2)\).
It satisfies
\begin{equation}\label{eq:crossing}
 5.4<\lambda<6,\qquad E(\lambda-1)=(\lambda-2)\log 2.
\end{equation}
For some \(\delta>0\), uniformly in \eqref{eq:bracket},
\begin{align}
 C_5(n)&=(B_{n,k}+B_{n,k+1})(1+O(e^{-\delta n})),\label{eq:pair}\\
 \log C_5(n)&=n M(t)+O(\log n).\label{eq:rate}
\end{align}
The same logarithmic estimate holds for \(C_5^*(N)\) when
\(L_{n-1}<N\le L_n\). With \(g_*=G(\lambda)\),
\begin{equation}\label{eq:spectra}
 \Cl(C_5(n)^{1/n})=[e^{g_*},\phi],\qquad
 \Cl\left(\frac{\log C_5^*(N)}{\log N}\right)
 =\left[\frac{g_*}{\log\phi},1\right].
\end{equation}
In particular \(N^{0.9}<C_5^*(N)=o(N)\) for all sufficiently large \(N\).
\end{theorem}

\begin{proof}
For \(t>3\) we have \(t^2G'(t)=\log((t-1)/(t-2)^2)\).
Thus \(G\) increases strictly up to \(c\), where it equals
\(\log\phi\), and decreases strictly thereafter. On \([c,2c]\)
the two branches of \(M\) have opposite monotonicities.
The signs of \(G(t)-G(t/2)\) at \(27/5\) and \(6\) follow from
\(22^{22}>5^5\,34^{17}\) and \(5^5<2^{12}\), respectively.
This proves \eqref{eq:crossing}, and the range of \(M\) is
\([g_*,\log\phi]\).

For \(a_i\le n\), \(i\ge3\), uniformly,
\begin{equation}\label{eq:cost}
 \log B_{n,i}=nG(n/2^i)+O(\log n).
\end{equation}
To see this, put \(a=2^i\) and first use upper argument \(b=n-a\)
and cutoff \(a\). For \(2a\le b\), the largest term is the last.
Stirling gives \(\log\binom ba=a E(b/a)+O(\log n)\).
For \(b\le2a\), the largest term in the full row is included, so
the sum is between \(2^b/(b+1)\) and \(2^b\). In either case restoring
the shift \(i+3\) in the upper argument costs a factor at most
\(2^{i+3}\) by Pascal addition. Increasing the cutoff by one costs
a factor at most \(n+1\) by the ratio of adjacent terms.

In fact \eqref{eq:pair} and \eqref{eq:rate} hold on the wider interval
\(3.5\le t\le7.5\). The selected scales are both present there for
large \(k\). For \(i<k\) we have \(n/2^i\ge2t\ge7\).
For \(i>k+1\) we have \(n/2^i\le t/4<2\). By the monotonicity
of \(G\) on either side of \(c\), every other active scale has
rate at most \(\max\{G(2),G(7)\}<G(6)\), using \(2^{11}<5^5\).
One of \(t,t/2\) belongs to \([3,6]\), where \(G\ge G(6)>0\).
This uniform gap absorbs all polynomial factors in \eqref{eq:cost}
and the error in \eqref{eq:fiveexact}. It also shows that \(C_5(n)\)
eventually exceeds every polynomial. Since
\(J(n+1,0)\le 2J(n,0)+1\), it follows that \(C_5(n+1)\le3C_5(n)\)
eventually. Hence \(C_5(n)/3\le C_5^*(N)\le C_5(n)\) in the stated range.

Rounding \(t2^k\) for fixed \(t\in[c,\lambda]\) realizes every
value of \(M\) in the limit. Compactness gives the converse, and
\eqref{eq:inverse} gives the prefix spectrum, with attainment already
at \(N=L_n\). The lower endpoint is greater than \(0.9\) since
\(g_*>(17/27)\log 2\) and \(\phi^{23}<2^{16}\).
Finally Theorem~\ref{thm:profiles} gives \(C_5(n)/L_n=O(n^{-1/2})\).
This also bounds \(C_5^*(N)/N\) up to a constant since \(L_n\le2L_{n-1}\).
\end{proof}

For orientation, \(\lambda\simeq5.403497879\),
\(e^{g_*}\simeq1.547424889\) and \(g_*/\log\phi\simeq0.907276515\).

\subsection{The local growth ratio}
An exponential rate alone cannot determine what fraction of the
fives in \(W_n\) were already in its prefix \(W_{n-1}\). For that
we need \(C_5(n-1)/C_5(n)\). We first compute the ratio for each of
the two binomial sums, then combine them with their actual weights.
For \(b,J\ge0\) let \(S(b,J)=\sum_{j=0}^J\binom bj\).
Give \(X\) the distribution \(\Pr(X=j)=\binom bj/S(b,J)\) on
\(0\le j\le J\), and put \(\mu=\mathbb EX\).

\begin{lemma}\label{lem:mean}
For \(b>0\),
\[
 \frac{S(b-1,J)}{S(b,J)}=1-\frac{\mu}{b},\qquad
 0\le\min\{J,b/2\}-\mu\le\sqrt b/2 .
\]
\end{lemma}
\begin{proof}
The ratio follows by summing
\(\binom{b-1}j=(1-j/b)\binom bj\). Moving an index by
\((j+1)\binom b{j+1}=(b-j)\binom bj\) gives
\begin{equation}\label{eq:moment}
 b-2\mu=(b-J)\frac{\binom bJ}{S(b,J)},\qquad
 \mathbb E[(b-2X)(J-X)]=\mu .
\end{equation}
For the second equality, the sum for
\(\mathbb E[(b-X)(J-X)]\) becomes that for
\(\mathbb E[X(J-X+1)]\) after shifting. Thus \(\mu\le b/2\),
and \((b-2\mu)(J-\mu)=\mu-2\operatorname{Var}(X)\le b/2\).
The two factors are nonnegative, giving the bound.
\end{proof}

With the scales of \eqref{eq:bracket} set
\begin{equation}\label{eq:weights}
 w(u)=1-\min\{1/(u-1),1/2\},\qquad
 w_i=w(n/2^i),\qquad p_i=\frac{B_{n,i}}{B_{n,k}+B_{n,k+1}}
 \quad(i=k,k+1).
\end{equation}
For every fixed integer \(s\),
\begin{equation}\label{eq:shift}
 \frac{C_5(n+s)}{C_5(n)}=\sum_{i=k}^{k+1}p_i w_i^{-s}+o(1).
\end{equation}
Indeed along any subsequence on which \(t\) tends to a limit, the
ratio \(B_{n-1,i}/B_{n,i}\) differs from \(w_i\) by \(o(1)\)
by the lemma, also when the limiting cutoff is at the middle.
This persists under bounded shifts. Take a finite product or its
reciprocal and use the wider interval in the proof of
Theorem~\ref{thm:trough}. Compactness gives the asserted error.
If \(t\) tends to a value below \(\lambda\), we have \(p_k\to1\)
by \eqref{eq:cost}. Above \(\lambda\) we have \(p_k\to0\).

\subsection{Where the two scales exchange dominance}
There is a logarithmic displacement from the crossing of the rates.
Put
\begin{align*}
 R_*&=\frac{\lambda-1}{\lambda-2},&
 D_*&=\sqrt{\frac{\lambda-1}{2\pi(\lambda-2)}}
            \frac{\lambda-2}{1-1/(\lambda-2)},\\
 d&=n-\lambda m-k-3,&
 v&=d+\frac{\log m}{2\log(2/R_*)}.
\end{align*}

\begin{proposition}\label{prop:switch}
Whenever \(k\to\infty\) and \(d=o(\sqrt m)\),
\begin{equation}\label{eq:switch}
 \frac{B_{n,k}}{B_{n,k+1}}=(1+o(1))\,2D_*(R_*/2)^v.
\end{equation}
\end{proposition}

\begin{proof}
For \(b=(\lambda-1)m+d\), Taylor expansion of \(E\) at \(\lambda-1\)
gives \(m E(b/m)=m(\lambda-2)\log 2+d\log R_*+O(d^2/m)\).
Stirling therefore gives
\[
 \binom bm=(1+o(1))\,2^{(\lambda-2)m} R_*^d
            \sqrt{\frac{\lambda-1}{2\pi m(\lambda-2)}}.
\]
Moving to \(m+1\) multiplies this by \(\lambda-2+o(1)\).
By Lemma~\ref{lem:mean} and \eqref{eq:moment},
\(\binom b{m+1}/S(b,m+1)\to1-1/(\lambda-2)\).
For the other scale the upper argument is \(b'=(\lambda-2)m+d-1\).
The cutoff \(2m+1\) exceeds \(b'/2\) by a positive fraction of \(b'\).
The full binomial distribution has variance \(b'/4\), so Chebyshev's
inequality gives \(B_{n,k+1}=(1+o(1))\,2^{b'}\).
Dividing proves \eqref{eq:switch}. In particular the integer rounding
of \(n\) affects the relative weights even in the limit.
\end{proof}

\section{Positions within a generation}\label{sec:positions}

The upper and lower growth rates for \(C_5(n)\) describe the total count.
To locate the fives we need the ratios in \eqref{eq:shift}. We will
also track the first correction to the frequencies of the two common
letters \(1,3\).

\subsection{A family of distribution functions}
Split the unit interval into two intervals of relative lengths \(r,q\).
Give them masses \(w,1-w\), where \(0<w<1\), and repeat independently
on each subinterval with the same proportions. Write \(Q_w\) for the
distribution function. It satisfies
\begin{equation}\label{eq:split}
 Q_w(rx)=wQ_w(x),\qquad Q_w(r+qx)=w+(1-w)Q_w(x)
 \qquad(0\le x\le1).
\end{equation}
\begin{lemma}\label{lem:law}
There is a unique continuous distribution function satisfying
\eqref{eq:split}. It is strictly increasing on \([0,1]\) and depends
continuously on \(w\) in the uniform norm. We have \(Q_r(x)=x\) there.
The measures for any two different weights are mutually singular.
\end{lemma}

\begin{proof}
Start with \(x\mapsto x\) on \([0,1]\). At each step use the previous
function on the right sides of \eqref{eq:split} to define the next
one. This preserves continuity, monotonicity and the endpoints.
The operator contracts uniform distances by a factor at most
\(\max(w,1-w)\), giving existence and uniqueness. Changing \(w\) to
\(v\) in one application costs at most \(|w-v|\), so
\(\|Q_w-Q_v\|_\infty\le |w-v|/\min(w,1-w)\).
At depth \(d\) the maximum interval length is \(r^d\), and every
interval has positive mass. This proves strict increase. At \(w=r\)
the initial function is fixed.

Let a measure \(\mu\) be dominated by both laws for \(w,v\).
On each depth-\(d\) interval its mass is at most the geometric mean
of the two masses. The sum of the geometric means over the partition is
\[
 \left(\sqrt{wv}+\sqrt{(1-w)(1-v)}\right)^d .
\]
The base is less than one for \(w\ne v\) by strict Cauchy--Schwarz.
Thus \(\mu=0\), proving mutual singularity. In particular every law
except \(Q_r\) is singular with respect to Lebesgue measure.
\end{proof}

\subsection{Three profiles}
We compare the counts of ones and threes with their limiting
proportions \(1-r/2\) and \(r/2\), proved below. Write \(U\) for the
excess of ones and \(V\) for the deficit of threes. The difference
\(V-U\) counts the twos, fours and fives together. Among these,
fives dominate, which suggests measuring both deviations in units
of \(C_5(n)\).
Use \eqref{eq:bracket} and \eqref{eq:weights}. Put
\[
 \beta(w)=\frac{1-w}{1+rw},\quad
 U(N)=C_1^*(N)-(1-r/2)N,\quad V(N)=rN/2-C_3^*(N).
\]
\begin{theorem}\label{thm:positions}
Uniformly for \(0\le x\le1\), with \(N=\lf{x L_n}\),
\begin{equation}\label{eq:position}
 \frac1{C_5(n)}
 \begin{pmatrix} C_5^*(N)\\ U(N)\\ V(N)\end{pmatrix}
 =\sum_{i=k}^{k+1} p_i Q_{w_i}(x)
 \begin{pmatrix}1\\ \beta(w_i)\\ 1+\beta(w_i)\end{pmatrix}+o(1).
\end{equation}
\end{theorem}
For instance, \(Q_w(r)=w\). At \(n=4m\) we have \(p_k\to1\) and
\(w_k=2/3\), so the first fraction \(r\) of the positions contains
asymptotically two thirds of all fives. At \(n=6m\) we have
\(p_{k+1}\to1\) and \(w_{k+1}=1/2\), giving half instead.

\subsection{A signed statistic}
It suffices to track two additive quantities on a prefix. One is
the number of fives. We choose the other so that, together with the
even counts, it gives both \(U\) and \(V\). For each quantity we
need its value on complete rows and a bound on what remains when
the prefix cuts a row in two.

For any finite word \(s\), let \(C_i(s)\) count occurrences of
\(i\) in \(s\), so \(C_i(W_n)=C_i(n)\). Define the additive statistic
\[
 I(s)=\tfrac r2|s|-C_3(s)-C_5(s),\qquad I_n=I(W_n).
\]
For the prefix \(s\) of \(W\) of length \(N\), we have
\[
 V(N)=I(s)+C_5^*(N),\qquad U(N)=I(s)-C_2^*(N)-C_4^*(N).
\]
We first bound \(I\) on \emph{every} prefix of a row, including
rows whose index grows with \(n\).

Let \(M(s)\) count the marked letters (all letters except \(1\)).
Let \(B(s)\) count adjacent pairs of marked letters, with equal pairs
counted twice. Then
\begin{equation}\label{eq:runs}
 2M(s)-B(s)-1\le |R(s)|\le 2M(s)+1 .
\end{equation}
Indeed, for nonempty \(s\), the run count is
\(2M(s)-B(s)+1\) minus the number of marked endpoints, counting
both endpoints in a one-letter word. This follows by summing the changes
of letter along the word. The stack gives \(B(X_j)=0\) for \(j\ge2\).
By the plain joins and a cost of at most two per join,
\(B(X_1)=O(n)\) and \(B(X_0)=O(n^2)\).
There are \(O(n^4)\) even letters on every row. This holds for
\(j\ge4\) by the stack and for \(j\le3\) since the plain joins embed
\(X_j\) in \(W_{n+j}\).

For \(s\) a prefix of row \(j<d\) ending at a run boundary, put
\(v=R(s)\), a prefix of row \(j+1\). The equality
\(|s|=\sum_{\ell\in v}\ell\), with multiplicity, gives
\[
 2\bigl(I(s)+rI(v)-rC_5(v)\bigr)=
 |v|-2M(s)+2(C_2(s)+C_4(s))+r(C_2(v)+3C_4(v)).
\]
The right side is \(O(n^4)\) by \eqref{eq:runs}. For a general prefix
discard its last run if cut in two. At most five letters are lost.
By \eqref{eq:H} and monotonicity of \(J(n,j)\) in \(j\), every row
\(j\ge6\) has at most \(J(n,0)\) fives. For \(j<6\) it has at most
\(C_5(n+6)\), since joins do not delete fives and the stack has at
least six levels. Both bounds are \(O(C_5(n))\) by \eqref{eq:fiveexact}
and \eqref{eq:shift}. Since \(n^4=o(C_5(n))\), the identity for \(I\)
gives \(\abs{I(s)}\le r\abs{I(v)}+\kappa C_5(n)\) with \(\kappa\) independent
of the row. The errors accumulated on the way to the leaf sum to
at most \(\kappa C_5(n)/(1-r)\). The leaf has length at most 26, so
\begin{equation}\label{eq:partialI}
 \abs{I(s)}+C_5(s)=O(C_5(n))
\end{equation}
uniformly on prefixes of all retained rows.

On the whole word we have \(I(v)=I_{n+1}-I_n\).
Since \(1-r=r^2\), the same identity gives
\begin{equation}\label{eq:response}
 I_{n+1}+r I_n=C_5(n+1)-C_5(n)+O(n^4).
\end{equation}
For fixed \(h\ge0\), this implies
\begin{equation}\label{eq:lag}
 \frac{I_{n-h}}{C_5(n)}=\sum_{i=k}^{k+1}p_i\beta(w_i) w_i^h+o(1).
\end{equation}
Indeed, the errors after subtracting the proposed main terms at
\(h\) and \(h+1\) satisfy \(e_h+r e_{h+1}=o(1)\) by
\eqref{eq:shift}, \eqref{eq:response} and
\(\beta(w)(1+rw)=1-w\). For each fixed number of iterations the
polynomial remainder divided by \(C_5(n)\) vanishes. The remaining term
is bounded by an absolute constant times a power of \(r\), by
\eqref{eq:partialI} and monotonicity of \(C_5(n)\).

\subsection{Passing from rows to positions}
\begin{proof}[Proof of Theorem~\ref{thm:positions}]
Split \(W_n\) repeatedly at the joins. For a fixed number of splits,
we can compute the limiting share carried by each complete row.
Only one row at that depth can contain the cut. We will use
\eqref{eq:partialI} to make its contribution small by increasing
the depth after taking the generation limit.

Pass to a subsequence on which \(t\), the two weights \(p_i\), and
the cut fraction converge. Use bars for limiting parameters.
A left step from row \((n,j)\) leads to \((n-1,j)\), and a right
step leads to \((n-1,j+1)\). For fixed depth \(h\) these splits
are available for large \(n\) by \eqref{eq:height}.
They involve bounded edits near the join. A path with \(j\)
right steps gives row \((n-h,j)\). Write
\(b_w(h,j)=w^{h-j}(1-w)^j\). The following are the limits on that row:
\begin{align*}
 |X_j(n-h)|/L_n &\longrightarrow b_r(h,j),\\
 C_5(n-h,j)/C_5(n) &\longrightarrow
         \sum_i\bar p_i b_{\bar w_i}(h,j),\\
 I(X_j(n-h))/C_5(n) &\longrightarrow
         \sum_i\bar p_i\beta(\bar w_i)b_{\bar w_i}(h,j).
\end{align*}
For \(j=0\) use \eqref{eq:lengthrange}, \eqref{eq:shift} and
\eqref{eq:lag}. For the induction subtract the left child from the
parent. Each edit has bounded cost for each statistic and
\(b_w(h,j)-b_w(h+1,j)=b_w(h+1,j+1)\).

For clarity, consider the proposed profile for \(I\). On the interval
of each path give each summand its displayed limiting mass and use
\(Q_{\bar w_i}\) in the local coordinate. This agrees with the parent
by \eqref{eq:split}. A prefix of an edited join differs by at most
six letter edits from a prefix of the unedited concatenation. This
follows by matching everything before and after the edited segment,
stopping at its start if the cut lies inside. Pass to a further
subsequence on which the cut is in a single child. For a right child
subtract the length and statistic of the full left child. Hence the
difference between the limiting actual and predicted statistics is
unchanged by descent, including at a common endpoint.

Such a limiting actual statistic exists after passage to a subsequence
by \eqref{eq:partialI}. After \(h\) steps its absolute value in the
remaining partial row, normalized by \(C_5(n)\), is at most
\(C\lim C_5(n-h)/C_5(n)\le C(9/10)^h\) by \eqref{eq:shift}.
Here \(1/2\le\bar w_i\le9/10\), and the same geometric bound holds
for the predicted mass. Taking \(h\) arbitrarily large makes the
original difference zero. The proof for \(C_5\) is identical.
Since the even counts are \(O(n^4)=o(C_5(n))\), this proves all three
claims along the subsequence. A violation of uniformity would give a
sequence of choices with error bounded away from zero. Extracting the
same limits and using Lemma~\ref{lem:law} gives a contradiction.
\end{proof}

\subsection{The largest frequency among arbitrary prefixes}
Return to \eqref{eq:window}, now with \(L_{n-1}<N\le L_n\).
Write \(h=\log_\phi N\) and put
\[
 B(y)=\frac{\sqrt{5\phi}}2\,\frac{\nd(y)}{\phi^2-\Phi(y)},\qquad
 \beta_0=\beta(r)=\frac1{\phi\sqrt5}.
\]
\begin{theorem}\label{thm:sharp}
Uniformly for these \(n,N,k\),
\begin{equation}\label{eq:frequency}
 \frac{\sqrt m}{N}
 \begin{pmatrix} C_5^*(N)\\ U(N)\\ V(N)\end{pmatrix}
 = B(y)\begin{pmatrix}1\\ \beta_0\\ 1+\beta_0\end{pmatrix}+o(1).
\end{equation}
One can replace \(\sqrt m\) by \(\sqrt h\) and \(B\) by \(\sqrt c\,B\).
There is a unique positive solution \(y_*\) to
\(y_*(\phi^2-\Phi(y_*))=\nd(y_*)\), and
\begin{equation}\label{eq:sharp}
 \Cl\left(\sqrt{\log_\phi N}\,\frac{C_5^*(N)}N\right)
   =\left[0,\frac{\sqrt{5\phi c}}{2}y_*\right].
\end{equation}
The two endpoints are the limit inferior and limit superior.
The limiting frequencies of \(1,2,3,4,5\) are
\((1-r/2,0,r/2,0,0)\).
\end{theorem}
\begin{proof}
We have \(1/2\le N/L_n\le1\) and \(h\sim n\).
On a subsequence with \(y\) tending to a finite value we have
\(n/m\to c\). By \eqref{eq:cost} the dominant weight is that for
scale \(m\), with \(w(n/m)\to r\). The proof of
Theorem~\ref{thm:positions} applies with \(t\to c\) from either
side by the wider interval in Theorem~\ref{thm:trough}.
Since \(Q_r(x)=x\), dividing \eqref{eq:Fprofile} by \eqref{eq:Lprofile}
gives \eqref{eq:frequency}. If \(|y|\to\infty\), both sides tend to
zero by those same estimates and \eqref{eq:partialI}. These two cases
exhaust subsequences after further extraction and also prove the
version with \(\sqrt h\).

The function \(y(\phi^2-\Phi(y))-\nd(y)\) has derivative
\(\phi^2-\Phi(y)>0\) and changes sign between zero and one.
The derivative of \(B\) has the opposite sign to this function,
so \(y_*\) uniquely maximizes \(B\). The maximum of \(\sqrt c\,B\)
is the right endpoint of \eqref{eq:sharp}. Every positive value up
to it occurs as a limit by choosing a fixed \(u\) with that value
of \(\sqrt c\,B(u)\) and taking \(n=\lf{n_k+u\sigma_k}\) and
\(N=L_n\). The value zero follows
by closure. The scaled frequency is bounded by \eqref{eq:frequency},
giving the asserted extrema. The letter densities follow from
\eqref{eq:frequency} and the polynomial bound on the even counts.
\end{proof}
Numerically, \(y_*\simeq0.191809276\) and the sharp upper endpoint
is about \(0.518865451\). Thus the limiting frequency profile
reaches its maximum about \(0.192\) standard deviations past
the center \(n_k\) of the Gaussian for the rescaled count.

\section{Frequencies of finite words}\label{sec:windows}
By Theorem~\ref{thm:sharp}, the probability that a letter chosen
uniformly from the first \(N\) letters is a one or a three tends to one. The frequencies alone
tell us little about their order. We now choose several consecutive
letters and compare their joint distribution with that of a specific
word on \(1,3\). Any block containing a five witnesses a difference
between the two distributions.

Let \(\xi\) be the Fibonacci word \seq{003849}, the fixed point
beginning with \(0\) of the substitution
\(\eta\colon 0\mapsto01,\ 1\mapsto0\).
Code it by \(\pi\colon 0\mapsto13,\ 1\mapsto11\).
A \emph{window} of length \(s\) is a block of \(s\) consecutive letters.
Let \(\mu_s\) be the limiting distribution of length-\(s\) windows
in \(\pi(\xi)\), whose existence we prove below. Write \(\nu_{N,s}\)
for the distribution from the \(N-s+1\) overlapping windows in
the first \(N\) letters of \(W\), with equal weight on each start.
We use total variation \(\TV(\nu,\mu)=\sup_A|\nu(A)-\mu(A)|\),
where \(A\) ranges over sets of words.

\begin{theorem}\label{thm:windows}
For every fixed \(s\ge1\),
\begin{equation}\label{eq:relative}
 \TV(\nu_{N,s},\mu_s)\asymp_s C_5^*(N)/N.
\end{equation}
Uniformly for \(1\le s\le N\) as \(N\to\infty\),
\begin{equation}\label{eq:uniform}
 \TV(\nu_{N,s},\mu_s)=O\left(\min\{1,s/\sqrt{\log N}\}\right).
\end{equation}
Thus the distributions approach one another even for
\(s=o(\sqrt{\log N})\).
\end{theorem}

We will count how often a window belongs to an arbitrary set \(A\)
of words. We first compute the model probability of \(A\) and bound
the error in counts on finite Fibonacci words. We then show how
to obtain a row of the stack from the next row by a substitution
and a controlled number of edits. Each edit affects some window
starts. Summing their contributions gives the discrepancy for \(W\).

\subsection{An exact formula for the model}
Put \(G_i=\pi\eta^i(0)\). Then \(G_0=\word{13},\,G_1=\word{1311}\)
and \(G_{i+2}=G_{i+1}G_i\). Let \(b\) be least with \(|G_b|\ge s\)
and put \(T=G_b\). We have \(|T|\le2s\) and \(b=O(\log(2s))\).
To count starts in a finite word \(x\), temporarily pad it on the
right with \(T\). For a set \(A\) of length-\(s\) words, let \(H_A(x)\)
count starts in \(x\) for which the window in \(xT\) belongs to \(A\).
This convention gives one window per letter of \(x\). When
\(|x|\ge s\), the last \(s-1\) starts use the padding and must be
discarded to obtain the empirical distribution on \(x\). Set
\begin{equation}\label{eq:mu}
 \mu_s(A)=\frac{H_A(G_{b+1})+rH_A(T)}{|G_{b+1}|+r|T|},
 \qquad D(x)=H_A(x)-|x|\mu_s(A).
\end{equation}
This is a probability law supported on length-\(s\) words.
The discrepancy \(D\) has absolute value at most \(|x|\) and
\[
 |D(xy)-D(x)-D(y)|\le s.
\]
Only starts near the end of \(x\) can see the change in continuation.
There is exact additivity if \(y\) begins with \(T\).
Thus \(D(G_i)\) satisfies the Fibonacci recurrence from \(i=b\) on.
By \eqref{eq:mu} its growing coefficient vanishes. More precisely,
\[
 D(G_{i+1})=-rD(G_i),\qquad |D(G_i)|\le2s r^{i-b}\quad(i\ge b).
\]
Every prefix of \(\pi(\xi)\) therefore has discrepancy \(O(s)\).
Indeed, descend through the concatenations making up a sufficiently
large \(G_i\). Whenever the prefix goes into the second child,
remove the complete first child. If the remaining prefix has length
at least \(|T|\), it starts with \(T\), so the cost is just the
discrepancy of that first child. Sum the geometric bounds until the
remainder is shorter than \(T\) or the block index is at most \(b+1\).
The final cut and remainder cost \(O(s)\). Discarding the last \(s-1\)
starts and normalizing by the number of valid starts proves the claimed
interpretation of \(\mu_s\).

For a binary word \(z\) and \(i\ge0\), let
\(D_i(z)=D(\pi\eta^i(z))\), and set
\[
 f_i=r^{\max(0,i-b-1)}.
\]
A single insertion or deletion changes \(D_i\) by \(O(sf_i)\),
uniformly in \(A,s,i\). For \(i\le b\) a letter produces at most
\(2s\) symbols and cutting and joining costs \(O(s)\).
For \(i>b\) the two possible blocks are \(G_i,G_{i-1}\).
Both start with \(T\), so the cost is at most \(2sf_i\) by exact
additivity. In either case \(|D_i(z)|\le 2sf_i|z|\).

\subsection{How the substitution arises}
For a word \(u\), pair consecutive letters from the beginning,
ignoring a final singleton. Write \(z(u)\) for the binary word recording
a \(0\) for each pair containing a mark and a \(1\) for \(\word{11}\).
Thus \(z(u)\) remembers which pairs are marked. Decoding by \(\pi\)
puts a three in the second position of every marked pair, regardless
of the original mark and its position. We compare \(u\) with this
decoding and compare the binary pair labels of successive rows
using \(\eta\).

Suppose \(u\) is a prefix of \(X_j\) with \(6\le j<d\).
Drop a possible cut run, giving a prefix with run lengths \(v\)
in \(X_{j+1}\). Marks in \(X_j\) are isolated and the run lengths
are \(1,3,5\) except possibly a terminal \(4\).
Group the runs two at a time. Writing \(*\) for a mark, the basic
possibilities are
\[
\begin{array}{c|cccc}
 \text{run lengths}&\word{31}&\word{11}&\word{13}&\word{11}\\\hline
 \text{letters}&111*&1*&*111&*1\\
 \text{pair code}&10&0&01&0
\end{array}
\]
The first run decides between the first two columns and the last
two throughout. For example, the pair \(\word{31}\) in \(v\) has
label \(0\). In \(u\) it produces the pairs \(11,1*\), with labels
\(\word{10}\). With the opposite orientation, \(\word{13}\) has the
same label \(0\) but produces \(*1,11\), with labels \(\word{01}\).
In either orientation \(\word{11}\) in \(v\) has label \(1\) and
produces a single marked pair, with label \(0\). Replacing a run of
three ones by five ones adds just one unmarked pair. A terminal four, an unpaired run or a cut run costs \(O(1)\)
edits. The alternative substitution
\(\eta'(0)=10,\ \eta'(1)=0\) satisfies
\(\eta(z)0=0\eta'(z)\), so changing orientation needs at most
two edits of the binary word. Likewise, moving the initial one of a word of pairs
\(\word{13},\word{11}\) to its end converts those pairs into
\(\word{31},\word{11}\) in the same order. Converting marks to
threes in \(u\) costs at most \(2(C_5(n,j)+1)\) edits. Thus fives
in row \(j\) affect the decoding of \(u\), while fives among the
run lengths in row \(j+1\) affect the substitution.
By \eqref{eq:H}, the resulting bounds in insertion and deletion
distance are
\begin{align*}
 \operatorname{dist}(u,\pi z(u))&=O(1+J(n,j)),\\
 \operatorname{dist}(z(u),\eta z(v))&=O(1+J(n,j+1)).
\end{align*}

\subsection{Summing the errors}
Define \(U(n,j)=\sum_{i\ge0} f_i J(n,j+i)\).
Iterate the second edit estimate, applying \(D_i\) at step \(i\).
At the leaf \(z\) has bounded length. Since \(J(n,j)\) decreases
with \(j\), the first edit estimate and the bound on the cost of one
edit now give
\[
 |D(u)|=O\bigl(s(1+d-j+U(n,j))\bigr),\qquad 6\le j\le d.
\]
To reach level zero observe that
\(U(n+1,j)\ge U(n,j)+U(n,j+1)\) by \eqref{eq:J}.
A prefix of a join is within six edits of a concatenation of two
child prefixes, so the additional cost is at most \(31s\).
A bound valid for every prefix of \(X_j\), \(0\le j\le6\), is
\begin{equation}\label{eq:budget}
 |D(u)|\le s\left[C\left(\binom{n+8}{7-j}+U(n,j)\right)-31\right]
\end{equation}
for a sufficiently large absolute \(C\). This holds at \(j=6\)
by the preceding estimate and at \(n=12\) by bounded length.
Pascal addition gives the induction.

\begin{proof}[Proof of Theorem~\ref{thm:windows}]
First, \(U(n,0)\le(b+4)J(n,0)\) by summing the weights.
For \(L_{n-1}<N\le L_n\) we have \(J(n,0)\sim C_5(n)\asymp C_5^*(N)\)
by \eqref{eq:fiveexact} and \eqref{eq:rate} with the one-step
bound on the truncated sums. This dominates every polynomial in \(n\).
For \(2s\le N\), \eqref{eq:budget} therefore bounds the total variation
by \(O(s(1+\log s)C_5^*(N)/N)\), since the change to ordinary counts
and their normalization costs \(O(s/N)\).
The event that the first letter of a window is a five has model
probability zero. It accounts for at least \(C_5^*(N)-s+1\) valid starts,
giving the lower bound in \eqref{eq:relative}.

For fixed \(s\) these bounds prove \eqref{eq:relative}. When \(s\)
grows, the factor \(b+4\) in the upper bound costs us a factor of
order \(\log s\). To remove it, we use decay in the row index \(j\).
Six steps of Pascal addition give
\[
 20J(n,j+3)\le J(n+6,j).
\]
By \eqref{eq:lengthrange}, \(L_{n+6}\le19 L_n\) eventually, since
\(\phi^6<19\). Also \(\sqrt n\,J(n,0)=O(L_n)\) by
Theorem~\ref{thm:sharp}. Hence, writing \(j=3a+u,\ 0\le u<3\),
\[
 \sqrt n\,J(n,j)\le 20^{-a}\sqrt{n+6a}\,J(n+6a,u)
       =O((19/20)^a L_n).
\]
Even with all weights replaced by one this gives
\(U(n,0)=O(L_n/\sqrt n)\). Use \eqref{eq:budget},
\(N\asymp L_n\), \(n\asymp\log N\) and \(\TV\le1\) to obtain
\eqref{eq:uniform}, including \(2s>N\).
\end{proof}

\section{How long can a window be?}\label{sec:cross}

The estimate \eqref{eq:uniform} treats starts near different fives
separately. In fact the fives can cluster so tightly that most of
these starts overlap. We now determine the scale at which a random
window first has an appreciable chance of seeing a five.
Write \(V_{N,s}=\nu_{N,s}\{w:5\in w\}\). Since the model has no fives,
\(V_{N,s}\le\TV(\nu_{N,s},\mu_s)\).

\begin{theorem}\label{thm:cross}
Let \(L_{n-1}<N\le L_n\), take \(m,k,y\) as in \eqref{eq:window},
and set \(\tau=\phi^2\), \(z=\log_\phi s/\sqrt m\). Define
\begin{equation}\label{eq:cross}
 \mathcal D(y,z)=1-
 \frac{\tau\bigl(1-\Phi(y+\tau z/\sigma)\bigr)
                  +\phi\Phi(y-z/\sigma)}{\tau-\Phi(y)} .
\end{equation}
Uniformly for \(1\le s\le N\) with \(z\) bounded, as \(N\to\infty\),
\[
 V_{N,s}=\mathcal D(y,z)+o(1),\qquad
 \TV(\nu_{N,s},\mu_s)=\mathcal D(y,z)+o(1).
\]
For each \(y\), the curve is zero at \(z=0\), increases strictly
and tends to one as \(z\to\infty\).
\end{theorem}

\begin{corollary}\label{cor:threshold}
For every nondecreasing integer function \(s=s(N)\) with
\(1\le s\le N\) eventually,
\begin{equation}\label{eq:threshold}
 \TV(\nu_{N,s},\mu_s)\longrightarrow0
 \qquad\Longleftrightarrow\qquad
 \log s=o(\sqrt{\log N}).
\end{equation}
Sufficiency holds without monotonicity. Necessity can fail for
nonmonotone choices of \(s\). Suppose that
\(y\to y_0\in\R\). If \(\log_\phi s/\sqrt{\log_\phi N}\to u\),
then \(V_{N,s}\) and the total variation distance tend to
\(\mathcal D(y_0,u\sqrt c)\) for finite \(u\), and to one
when \(u=+\infty\).
\end{corollary}

\subsection*{One five on average}
Round the center of a peak down to \(n=\lf{n_k}\) and take
\(N=L_n\), so that \(y\to0\).
Choose the window length to be the reciprocal of the frequency of
fives, rounded down,
\[
 s=\lf{N/C_5(n)}.
\]
By Theorem~\ref{thm:sharp}, \(s\asymp\sqrt{\log N}\).
A uniformly chosen window of this length contains one five on
average in the limit. Indeed, each five contributes to \(s\)
windows unless it lies within \(s-1\) letters of an end. Thus the
expected number of fives is
\[
 \frac{sC_5(n)+O(s^2)}{N-s+1}\longrightarrow1.
\]
Yet the probability of seeing even one five tends to zero.
Here \(\log s=o(\sqrt{\log N})\), so Theorem~\ref{thm:cross}
gives \(V_{N,s}\to\mathcal D(0,0)=0\). The few windows that meet
a cluster of fives account for the mean. This is compatible with
the uniform distribution in Theorem~\ref{thm:positions}, which
measures positions on the scale of the entire generation.

\subsection*{Counting windows in a finite generation}
\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{crossover.pdf}
\caption{Window lengths near the threshold. Left, the fraction
\(V_{L_n,s}\) for \(k=5,8\) at the generation nearest \(n_k\),
compared with \(\mathcal D(0,z)\). Right, the dependence on the
displacement within a peak, at four fixed logarithmic widths.}
\label{fig:cross}
\end{figure}

Figure~\ref{fig:cross} compares the limit with finite counts.
For example, in \(W_{937}\) windows of length \(47\) contain a five
in \(27.24\%\) of cases, compared with \(36.71\%\) from
\eqref{eq:cross}. At length \(4\,870\,847\), these figures are
\(87.08\%\) and \(86.80\%\). These counts do not require expanding \(W_n\).

For the finite curves we count the starts that avoid all fives.
The gaps between consecutive fives suffice for this calculation
once we also include the two end gaps. The proof of the limiting
profile below instead estimates whole rows of the stack.

\begin{proposition}\label{prop:gaps}
Let \(g_i\) be the lengths of the gaps free of fives in \(W_n\),
including the two ends, with just one gap if there are no fives.
For \(1\le s\le L_n\),
\[
 (L_n+1-s)(1-V_{L_n,s})=\sum_i\max(0,g_i+1-s).
\]
For a fixed \(s\), one record per row suffices to compute this sum.
From generation 12 through \(n\ge12\) there are at most \(n(n-12)\)
joins at levels below the current depth, and the stack at \(n\)
has at most \(n-3\) records.
\end{proposition}
\begin{proof}
Each avoiding window belongs to one gap. For a row free of fives
store its length. Otherwise store the lengths of its two outside
gaps and the sum for its internal gaps. A cut at a join shortens
only outside gaps, since it never deletes a five. Concatenate the
trimmed rows and the inserted word in order. Whenever both pieces
contain a five, the two meeting gaps form one new internal gap.
If one piece has no five it merely extends an outside gap.
The final row and any extra rows are computed directly from
\eqref{eq:transitions}. There are \(d\) joins at levels \(j<d\)
and \(d+1\) records. At generation \(a\ge12\) we have \(d\le a-4\)
by \eqref{eq:height}, giving the bounds.
\end{proof}

\subsection{Cutting the tree of rows}
To prove Theorem~\ref{thm:cross} we need two bounds. An upper bound
on the discrepancy must hold for every event on windows. For the
lower bound it suffices to show that few windows avoid fives, since
the model avoids them with probability one. We split the word into
rows until we can obtain one of two useful descriptions of a row.
On one part of the boundary its windows follow the Fibonacci model
up to a small error. On another part it contains a five and is short
enough for that five to affect nearby windows.

Write \(X_j(a)=R^j(W_a)\), and abbreviate
\[
 v=a_k=m+k+3,\qquad b=m+1,\qquad
 \omega(a,j)=\phi^{k-a+j}.
\]
Each descent from \((a,j)\) produces a left child \((a-1,j)\)
and a right child \((a-1,j+1)\), with a bounded edit at the join.
The ratio of \(\omega(a,j)\) to the weight of the left child is
\(\phi^{-1}=r\). For the right child the ratio is \(\phi^{-2}=q\).
Thus a scaled additive statistic is the weighted average of its two
scaled child values, up to the scaled cost of the edit. Since
\(r+q=1\), we may follow a path by choosing left or right with these
probabilities.

For an integer \(8\le t\le m/2\) start in the region
\[
 v\le a\le6m,\qquad 0\le j\le b,\qquad a-j\ge k+t .
\]
Stop on either side \(a=v\) or \(j=b\), or, in the interior,
on reaching the two diagonals \(a-j=k+t,k+t+1\).
A left step decreases \(a-j\) by one and a right step by two.
Stopping on both diagonals prevents a path from jumping past the
lower boundary. All rows used here are retained, since \(K(a)\le k+2\)
and \eqref{eq:height} gives depth at least \(a-k-7\).

The two sides have very few fives, except on two outer parts
specified below. On \(a=v,\ j\ge m/2+2\), only the scale \(2^k\)
can contribute to \eqref{eq:J}, with \(J(v,j+i)=1\) up to
\(j+i=b\) and zero beyond. On \(j=b,\ a<a_{k+1}\) the same holds
only at \(i=0\). Hence by \eqref{eq:T}, respectively,
\[
 T(v,j)=\fib_{v-j-k+2}-1,\qquad
 T(a,b)=\fib_{a-b-k+1}.
\]
By Lemma~\ref{lem:fib} the respective scaled lengths are
\(2\tau/\sqrt5\) and \(2\phi/\sqrt5\), up to \(O(\omega)\).
On both parts, \(|D(X_j(a))|=O(s(a+1))\) for every event, by the
deep-row edit estimate of Section~\ref{sec:windows}, since
\(J(a,j+i)\le1\).

On the interior diagonals the situation is different.
There \(j\ge6\) for large \(k\). Since \(a>v=a_k\) and
\(j<b=m+1\), the contribution of the scale \(2^k\) to \(J(a,j)\)
includes both \(\binom{a-v}{0}\) and \(\binom{a-v}{1}\).
Thus \(J(a,j)\ge2\). The correction bit can remove at most one
from this count, leaving at least one five by \eqref{eq:H}.
Also every retained row satisfies
\begin{equation}\label{eq:rough}
 |X_j(a)|+18\le1000\phi^{a-j}.
\end{equation}
Indeed the added constant absorbs the edit at a join and
\(\phi^{-1}+\phi^{-2}=1\). Induct from generation 12.
If a split is unavailable, the row is at most two levels above
the leaf by the depth transitions. Its length is at most
\(26\cdot5^2\), since each run has length at most five.

\subsection{The contributions from the two sides}
Recall the binomial distribution function \(A_d(l)\) of
Section~\ref{sec:profiles}. Set \(A_d(l)=0\) for \(l<0\).
We need two quantities at a starting point \((a,j)\).
The first weights each probability of reaching a side by the scaled
row length there. The second bounds the probability of reaching the
exceptional parts of the sides. Put
\begin{align*}
 P_t(a,j)&=\frac2{\sqrt5}\left\{
 \tau A_{a-v}(m+3-t-j)+
 \phi\bigl(1-A_{a-b-k-t}(m-j)\bigr)\right\},\\
 E(a,j)&= A_{a-v}(m/2+1-j)+1-A_{a-a_{k+1}}(m-j).
\end{align*}
Here a whole term \(1-A_d(l)\) is zero if \(d<0\).
The first probability in \(P_t\) asks for at most \(m+3-t-j\)
right steps in \(a-v\) trials. The second asks for at least
\(b-j\) right steps in time \(a-b-k-t\). These are the two
ways to reach a side with \(a-j\ge k+t\) at arrival.
Both functions obey the weighted average rule in the interior,
as can also be checked by Pascal addition.
On the two sides \(P_t\) takes the respective values
\(2\tau/\sqrt5\) and \(2\phi/\sqrt5\), and \(P_{t+2}\le P_t\).
On the interior diagonals \(P_{t+2}=0\).
The exceptional parts of the sides, \(a=v,\ j<m/2+2\) or
\(j=b,\ a\ge a_{k+1}\), have \(E\ge1\).

For a word \(x\) let \(Z_d(x)\) count positions with no five at
distance at most \(d\). Under a join \(x,y\mapsto w\),
\[
 Z_d(w)\le Z_d(x)+Z_d(y)+3.
\]
Indeed the deleted ends contain no five. A surviving letter retains
every five from its own child at its original distance, and at most
three letters are inserted. If \(2d<s\), then \(H_A(x)\le Z_d(x)+s\)
for the event \(A\) of avoiding fives. Use the position \(d\) steps
after each valid start, and allow \(s\) further starts for padding.

For \(X=X_j(a)\), uniformly in the event defining \(D\),
the two comparisons are
\begin{align}
 P_{t+2}(a,j)+\omega(a,j)(|D(X)|-|X|)&\le R_{t,s}(a,j),
   \label{eq:cutU}\\
 \omega(a,j) Z_d(X)&\le P_t(a,j)+R_{t,1}(a,j)
   \qquad (d\ge1000\phi^{k+t+1}),\label{eq:cutL}\\
 R_{t,s}(a,j)&=C\left(s(a+1)r^t+\phi^k E(a,j)\right).\nonumber
\end{align}
To prove them, check the stopping points first. On the ordinary
parts of the sides use the two length estimates and the bound on
\(D\), with \(\omega\le r^t\). On the exceptional parts use
\eqref{eq:rough}. On the interior diagonals, \(|D(X)|\le|X|\)
and \(Z_d(X)=0\) by \eqref{eq:rough} and the presence of a five.
For the induction, the first comparison costs \(O(s\omega)\)
at a join and the second costs \(O(\omega)\). The first term of
\(R_{t,s}\) pays for a level since \(r+q=1\), while the second
propagates exactly. This proves both comparisons.

\subsection{Matching the cuts}
\begin{proof}[Proof of Theorem~\ref{thm:cross}]
Take a subsequence on which \(n/m\) converges and \(z\to z_0\).
If \(n/m\) has limit different from \(c\), \eqref{eq:rate} at
the bracketing scales gives \(C_5(n)/L_n=O(e^{-\delta n})\) for some
\(\delta>0\), since \(G\) has a unique maximum at \(c\).
As \(\log s=O(\sqrt n)\), the relative upper bound in the proof
of Theorem~\ref{thm:windows} tends to zero. So does \(\mathcal D(y,z)\).

Suppose \(n/m\to c\). We apply the comparisons at any fixed descendant
\((a,j)=(n-l,j)\), \(0\le j\le l\). Eventually \(3.4m\le a\le3.8m\)
and \(j\le m/10\). The two tail bounds in Section~\ref{sec:profiles}
give \(E(a,j)\le2(0.97)^{m/2}\). Use
\[
 t_+=\lf{\log_\phi s}+2k+32,\qquad
 t_-=\lf{\log_\phi s}-2k-32 .
\]
In \eqref{eq:cutU} take \(t=t_+\), so \(s r^t\le r^{2k}\).
For \(z_0>0\) take \(t=t_-\), \(d=\lf{s/3}\) in \eqref{eq:cutL}.
Eventually \(t_-\ge2k+8\) and \(1000\phi^{k+t_-+1}\le d\).
Both errors are \(o(1)\) since \(2r^2<1\).

For either cut, including a bounded shift, \(t/\sqrt m\to z_0\).
The two normal coordinates in \(P_t\) are
\[
 \frac{a-v-\tau(m+3-t-j)}{\sigma\sqrt{m+3-t-j}}
    =y+\frac{\tau z_0}{\sigma}+o(1),\qquad
 \frac{a-b-k-t-\tau(m-j)}{\sigma\sqrt{m-j}}
    =y-\frac{z_0}{\sigma}+o(1).
\]
Indeed, relative to \(n-n_k\), the first numerator changes
by \(\tau t+O_l(1)\) because the cutoff decreases by \(t+O_l(1)\).
The second changes by \(-t+O_l(1)\) because the number of trials
decreases instead. Each denominator is \(\sigma_k\) times
\(1+O_l(m^{-1/2})\). The resulting error in the term involving \(y\)
tends to zero since \(y=o(\sqrt m)\). Apply the uniform CDF
estimate of Section~\ref{sec:profiles}. Also
\(|X|/L_n\to r^{l+j}\) by Section~\ref{sec:positions}, so
\(\omega(a,j)|X|=2(\tau-\Phi(y))/\sqrt5+o(1)\).
Thus \(P_t(a,j)/(\omega(a,j)|X|)=1-\mathcal D(y,z_0)+o(1)\).
Put \(D_0=\mathcal D(y,z_0)\). The upper comparison
\eqref{eq:cutU} controls the discrepancy for every event \(A\).
For the single event \(A_0\) of avoiding fives, use
\(H_{A_0}(X)\le Z_d(X)+s\) with \eqref{eq:cutL}. We obtain
\[
 |H_A(X)-|X|\mu_s(A)|\le D_0|X|+o(L_n),\qquad
 H_{A_0}(X)\le(1-D_0)|X|+o(L_n).
\]
For \(z_0=0\) the second bound is automatic.

Cut a prefix at a fixed depth \(l\) in the tree. It comprises
complete blocks and at most one incomplete block up to bounded
edits, at a cost \(O_l(s)=o(L_n)\) for either estimate.
The remaining block has length at most \((r^l+o(1))L_n\).
Let \(l\to\infty\) after \(n\to\infty\). Since \(N\ge L_n/2\),
discarding the padded starts and normalizing by \(N-s+1\)
gives an upper bound on the discrepancy for all events and a lower
bound on the probability of seeing a five. Since the model contains
no five, these bounds give
\[
 D_0-o(1)\le V_{N,s}\le\TV(\nu_{N,s},\mu_s)\le D_0+o(1).
\]
Finally \(\mathcal D\) is uniformly Lipschitz in \(z\)
by \(\Phi'\le1\) and \(\tau-\Phi\ge\phi\).
This proves uniformity by subsequence extraction. The stated
properties of the curve follow directly from \eqref{eq:cross}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
We use two monotonicity properties. The first concerns a single
prefix and holds for any choice of the function \(s(N)\). The second,
the hypothesis on \(s(N)\) itself, lets us pass to a later prefix
near a peak in the proof of necessity.

For fixed \(N\), \(V_{N,s}\) is nondecreasing in \(s\).
To see this, take \(s<N\) and let \(a\) of the \(N-s\) windows
of length \(s+1\) avoid fives. If \(a=0\), every longer window
already contains a five. Otherwise all \(a\) starts work at length
\(s\), as does the successor of the last such start. Hence
\[
 1-V_{N,s}\ \ge\ \frac{a+1}{N-s+1}\ \ge\
 \frac{a}{N-s}=1-V_{N,s+1}.
\]

Write \(h=\log_\phi N\). Since \(h\asymp m\), sufficiency follows
from \(\mathcal D(y,0)=0\) and the Lipschitz bound.
When \(y\to y_0\), \(h/m\to c\) so the claim for finite \(u\)
follows. For \(u=+\infty\), compare from below with
\(\lf{\phi^{U\sqrt h}}\) for arbitrary fixed \(U>0\) and send
\(U\to\infty\).

For necessity, take \(N\to\infty\) with
\(\log_\phi s(N)\ge\eps\sqrt h\). Choose the next larger dyadic
scale \(2m\) and round its central generation down to
\(n'=\lf{n_{k+1}}\). Put \(N'=L_{n'}\). Then \(N'\ge N\),
\(\log_\phi N'\le25h\) eventually by \eqref{eq:inverse},
and the new normal coordinate tends to zero. Monotonicity
of \(s(N)\) gives
\(s(N')\ge\lf{\phi^{(\eps/5)\sqrt{\log_\phi N'}}}\).
The latter window has limiting probability
\(\mathcal D(0,\eps\sqrt c/5)>0\) of containing a five.
This precludes convergence to zero.

To see why monotonicity matters, take
\(s(N)=\lf{\phi^{\sqrt{\log_\phi N}}}\) at \(N=L_{4\cdot 2^k}\)
and \(s(N)=1\) elsewhere. At the exceptional prefixes the normalized
logarithmic width tends to one. There \(z\to2\) and \(y\to+\infty\),
so Theorem~\ref{thm:cross} gives convergence to zero. At all other
prefixes apply Theorem~\ref{thm:windows} with \(s=1\).
\end{proof}

\section{Twos and fours in arbitrary prefixes}\label{sec:evenprefix}

We return to the counts of twos and fours in Corollary~\ref{cor:even}.
A prefix may stop just after a complete generation or near the end
of the next one. The new part contributes only to the error term for
twos. For fours it can change the term of order \((\log N)^3\), so
we keep its length \(B\) explicitly. Use \(P\) from \eqref{eq:osc} and
\(L_{n-1}<N\le L_n\), and write
\[
 h=\log_\phi N,\qquad \ell=\log_2 h,\qquad u=n-h-\ell,
 \qquad B=N-L_{n-1}.
\]
Thus \(u\) is bounded by \eqref{eq:inverse}, while \(B\) can be as small
as one.

\begin{theorem}\label{thm:evenprefix}
As \(N\to\infty\), uniformly up to both ends of each generation,
\begin{align}
 C_2^*(N)&=\frac{h^3}{6}\bigl(\ell+P(\ell)\bigr)+O(h^2\ell^2),
 \label{eq:twoPrefix}\\
 C_4^*(N)&=\frac{h^4}{48}-\frac{h^3\ell}{6}
   +h^3\left(\frac{u-1}{12}-\frac12-\frac{P(\ell)}{4}\right)
   +\frac{(\log_\phi B)^3}{12}+O(h^2\ell^2).\label{eq:fourPrefix}
\end{align}
In particular \(C_2^*(N)+C_4^*(N)=h^4/48+O(h^3)\).
\end{theorem}

\begin{proof}
Put \(a=n-1=h+\ell+u-1\).
Since \(P\) is Lipschitz, the change from \(\log_2 a\) to \(\ell\)
costs \(O(\ell/h)\) in its argument and value, including across integers.
Replacing \(a^3\) by \(h^3\) in \eqref{eq:Ctwo} costs \(O(h^2\ell^2)\).
At most \(\Delta C_2(a)=O(h^2\ell)\) twos are in the new part of the
prefix, proving \eqref{eq:twoPrefix}. By \eqref{eq:Cfour},
\[
 C_4(a)=\frac{h^4}{48}+\frac{h^3}{12}(\ell+u-1)-\frac{h^3}2
          -\frac{h^3}4\bigl(\ell+P(\ell)\bigr)+O(h^2\ell^2).
\]

To count the remaining fours, let \(t\) be least with \(L_t\ge B\).
For \(B\) sufficiently large we have
\[
 |R(W_{t-1})|\le L_{t-1}<B\le L_t\le |R(W_{t+2})|.
\]
The last inequality follows from \(L_{i+1}\ge3L_i/2\) eventually.
The words \(R(W_i)\) are nested for \(i\ge4\) by \eqref{eq:block}.
Consequently the first \(B\) letters of \(R(W_a)\) contain all
of \(R(W_{t-1})\) and form a prefix of \(R(W_{t+2})\), even if
\(t+2>a\). Since \(R(W_i)\) is precisely the block appended to
\(W_i\), it contains \(\Delta C_4(i)\) fours. This bounds the
number in the new part between \(\Delta C_4(t-1)\) and
\(\Delta C_4(t+2)\).
Both counts are
\[
 \frac{(\log_\phi B)^3}{12}
     +O\bigl((\log B)^2\log\log B\bigr)
\]
by \eqref{eq:inverse} and \eqref{eq:dC}. Bounded \(B\) gives a bounded
contribution. This proves \eqref{eq:fourPrefix} and the stated sum.
\end{proof}

\begin{corollary}\label{cor:fourth}
For the position \(b_j\) of the \(j\)-th four (\seq{306222}), put
\(v=(48j)^{1/4}\). Then
\begin{equation}\label{eq:fourPosition}
 \log_\phi b_j=v+2\log_2 v+O(1),\qquad b_j\asymp\phi^v v^{2\alpha}.
\end{equation}
\end{corollary}
\begin{proof}
Take \(N=b_j\). Then \(v^4=h^4-8h^3\ell+O(h^3)=(h-2\ell)^4+O(h^3)\).
In the factorization of the difference of fourth powers, the cubic
factor is at least \((h-2\ell)^3\). Hence \(v=h-2\ell+O(1)\).
Use \(v\sim h\) and exponentiate.
\end{proof}

\begin{corollary}\label{cor:loglaw}
For \(i\in\{2,4\}\), choose an occurrence of \(i\) uniformly among its
occurrences up to position \(N\), and let \(I\) denote its position.
For each \(0\le x\le1\),
\[
 \lim_{N\to\infty}\Pr\left(\frac{\log I}{\log N}\le x\right)
   =\begin{cases}x^3&i=2,\\ x^4&i=4.\end{cases}
\]
In both cases \(I/N\to0\) in probability.
\end{corollary}
\begin{proof}
The probability is \(C_i^*(\lf{N^x})/C_i^*(N)\).
For \(x>0\), replacing \(N\) by \(\lf{N^x}\) multiplies \(h\) by
\(x+o(1)\) and \(\ell\) by \(1+o(1)\). Apply Theorem~\ref{thm:evenprefix}.
For \(x=0\) the numerator vanishes. For the last assertion use
\(\lf{xN}\) with any fixed \(0<x\le1\). Both factors tend to one.
\end{proof}

\clearpage
\section*{Formal verification and computation}

The accompanying proof uses Lean 4.36.0 with mathlib at the matching
release. The namespace is \texttt{RunAppend}. Words are lists of
natural numbers. The run transform is an explicit scan, and
\texttt{limit\_value} identifies a letter of any sufficiently long
generation with the corresponding term of the infinite word.
The proof of the alphabet bound in \texttt{Paper/Stack.lean} uses
only the Lean standard library. The analytic development uses
mathlib, including its results on Stirling's formula and the
Gaussian integral.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Selected declarations in \texttt{RunAppend}\\
\midrule
Alphabet and endings & \texttt{term\_bound}, \texttt{infinitely\_often\_iff}, \texttt{ending\_block}\\
Exact counts & \texttt{H\_closed}, \texttt{five\_exact}, \texttt{length\_exact}, \texttt{GF.generating\_function}\\
Executable counter & \texttt{Streaming.histogram\_correct}, \texttt{Streaming.resources}\\
Profiles and growth & \texttt{fives\_profile}, \texttt{length\_profile}, \texttt{length\_spectrum}, \texttt{fives\_spectrum}\\
Exchange of scales & \texttt{shift\_uniform}, \texttt{switch\_limit}\\
Positions and densities & \texttt{uniform\_positions}, \texttt{sharp\_extremes}, \texttt{densities}\\
Finite words & \texttt{fibInitial\_limit}, \texttt{fixed\_windows}, \texttt{uniform\_windows}\\
Gap counts & \texttt{Gaps.gap\_sum}, \texttt{Gaps.hits\_probability}, \texttt{Gaps.updates\_le}\\
Growing windows & \texttt{window\_transition}, \texttt{window\_threshold}, \texttt{supercritical\_at\_peak}\\
Even letters & \texttt{prefix\_two}, \texttt{prefix\_four\_refined}, \texttt{fourPosition\_log}, \texttt{logarithmic\_law}\\
\bottomrule
\end{tabular}
\end{center}

Run \texttt{lake build Paper} in the Lean project to check the proofs.
The proof inventory gives the statements and axiom dependencies
for the numbered results. Error terms are expressed as explicit bounds
or limits. The formal series identity is checked in each degree
after truncation beyond that degree. Lean checks the number of stored
integer fields and row updates in Section~\ref{sec:counts}. The
arithmetic cost per update is a written argument.

\subsection*{Checking the constants}
Lean checks rational bounds for the growth rates, the displacement
\(y_*\) and the peak constant. For the logarithms we sum the series
for \(\tfrac12\log((1+x)/(1-x))\) with a geometric tail bound.
For \(0\le t\le1/5\) the degree-ten Taylor polynomial for
\(e^{-t^2/2}\) has error at most \(2\cdot10^{-13}\). Integrating the
error bound and testing the sign in the maximizing equation gives
\(0.19180927585<y_*<0.19180927590\). The resulting bounds for the
peak constant are \(0.5188654506\) and \(0.5188654508\).

\subsection*{Reproducing a count}
For example, \texttt{lake env lean --run Histograms.lean 65 65}
prints the generation, length and five counts in order. In addition
to the general correctness theorem, \texttt{Streaming.generation\_65}
checks the specific values for Chaffin's generation in the Lean kernel.
The Python counter uses the same recurrences for the counts in
Figures~\ref{fig:frequency}--\ref{fig:peaks}.
For Figure~\ref{fig:cross} we compared the exact counts from
Proposition~\ref{prop:gaps} with a second calculation applying \(R\)
directly to shared subwords. The comparison with the normal curve
uses floating-point arithmetic.

\subsection*{Use of computational tools}
OpenAI Codex assisted with the mathematical arguments, prepared
the manuscript and Lean development, and ran the calculations.
The formalization extends an earlier proof of the run-stack
invariant and the fourth differences from the same project.
Checking the formal statements does not check the correspondence
between those statements and the prose.

\end{document}